\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Exact State Budgets and Sharp Length Bounds for Randomised Sums over Finite Abelian Groups},pdfauthor={Junho Yeo},pdfsubject={Quotient counters, stochastic branching programs and two-sum promises}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\ord}{ord}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\priv}{\mathrm{priv}}
\newcommand{\pub}{\mathrm{share}}
\newcommand{\Law}{\mathcal L}
\newcommand{\clink}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dlink}[2]{\href{https://doi.org/#1}{#2}}
\newtheorem{principal}{Theorem}

\newcommand{\F}{\mathbb F}
\newcommand{\Gd}{\widehat G}
\newcommand{\Un}{\mathsf U}
\newcommand{\spanof}[1]{\langle #1\rangle}
\newcommand{\hd}{d_{\rm H}}
\newcommand{\KL}{D_{\rm KL}}

\begin{document}

\title[State budgets and length bounds for randomised sums]{Exact State Budgets and Sharp Length Bounds\\ for Randomised Sums over Finite Abelian Groups}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{21 December 2026}
\thanks{Preprint. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
A program with $K$ states reads a sequence of elements of a finite
abelian group. We characterise the output laws it can maintain on long
inputs, averaged uniformly within each sum class. For each program and
length, one mixture of quotient counters approximates the conditional
output laws for all sums. With private coins the
sum of the indices of its distinct kernels is at most $K$; with a
shared seed their maximum is at most $K$. Conversely, such mixtures
are realisable on every word. These budgets determine the eventual
minimum widths at every fixed success target.

For $K\ge2$ the worst shared error decays on the scale
$\exp(-\Theta(n/K^3))$ up to absolute factors, both in total variation
and in the residual weight of an entrywise decomposition. Our private bounds have inverse
exponential rate $O(K^5)$ in general and $O(K^3)$ under a rank
restriction, with polynomial prefactors. For zero testing in
$\F_p^{(p+1)/2}$, with $p$ an odd prime and $n-1\ge40000p^3\log p$,
success $2/3$ requires exactly $p(p-1)$ private states and $p$ shared
states.

For two promised sums, let $M$ be the least order of a quotient
separating them. At every width $2\le K<M$, the greatest length
allowing success $2/3$ is of order $T=K^2M/(M-K)$ in both models.
For success $1/2+\delta$, $0<\delta\le1/6$, it is of order
$T\log(1/\delta)$ with a shared seed, even if the seed can choose the
reading order. In contrast, at width two and $M>2$, private coins
allow positive advantage at precisely the first two lengths.
\end{abstract}
\maketitle

\section{What does it cost to remember a random choice?}

Consider testing whether the sum of a long list of vectors in $\mathbb F_3^2$ is zero. With a shared seed, choose one coordinate uniformly and count it modulo three. Accept with probability $2/3$ when the count is zero, and reject otherwise. A nonzero sum has at least one nonzero coordinate, so every input is classified correctly with probability at least $2/3$. The computation uses three states.

A private program can perform the same test with six states by storing the chosen coordinate and its count. Can it save a state by forgetting the choice partway through? With five states, even the optimal worst-case success tends to $1/2$ as the input length grows, although the stochastic transitions may depend arbitrarily on the length and position.

\paragraph{The cost of a mixture.}
A counter for $H\le G$ stores the coset of the running sum in $G/H$ and costs $[G:H]$ states. A mixture chooses one counter at the start and applies a possibly random readout to the final coset. The private cost of this representation is the sum of the indices of the distinct kernels, even when two kernels give isomorphic quotients. With a shared seed the cost is the largest index.

Theorem~\ref{thm:main} shows that these costs suffice to describe the limiting behaviour of arbitrary width-$K$ programs. One mixture within budget approximates the program's output law on every sum class, averaged uniformly over that class. The output of the mixture itself depends in law only on the sum. Thus a finite optimisation determines the eventual minimum width for any fixed promise, finite output alphabet and success target, even when the target equals the limiting optimum.

The approximation is about channels indexed by sums, not about every
word separately. For example, a program can remember whether its first
letter is zero. At length at least two its conditional output laws are
identical at all sums, even though two words of the same sum can give
opposite outputs. In the reverse direction the guarantee really does
hold for each word. This asymmetry is what makes the characterisation
useful for worst-case computation.

\paragraph{How quickly do the budgets become exact?}
At moderate accuracy an entropy argument gives an error of order
$\sqrt{K^3\log K/n}$. It selects a single cut and counts how many
translations of each posterior can be represented by the available
states. To obtain exponential decay we follow the whole state path.
With a shared seed, each path can retain its own quotient. The loss of
a character depends on how many other characters have at most that
loss. Summing in this order removes all dependence on the group size.
Theorem~\ref{thm:shared} gives a sharp inverse exponential rate of order
$K^3$. A second initial letter lets us control the sum of the
absolute Fourier coefficients, rather than the sum of their squares.
This gives a quotient mixture dominated entry by entry by the original
channel after scaling by one common factor.

For private coins the same pathwise conclusion is insufficient: many
different quotients could each fit by themselves and fail to fit
together. We give a test for when several sets of characters must be
covered by one family. If they could not, a coupling would force distinct
state trajectories to meet faster than small changes of measure could
separate them. To choose the final private family we apply the coupling to
a short list obtained after smoothing the path laws. This gives the general private bound in
Theorem~\ref{thm:private}. A weighted version gives a cubic rate when the
affordable dual subgroups have bounded generator ranks as specified there.

\paragraph{How long can a smaller counter work?}
For $d\ge2$, suppose instead that the sum in $\Z/2^d\Z$ is either zero
or $2^{d-1}$. Every proper quotient identifies these two residues.
Hence the two limiting budgets agree: a fixed advantage requires
$M=2^d$ states eventually. With one state missing, however, a private
program still succeeds with probability $2/3$ for lengths of order
$M^3$. With half the states the corresponding scale is $M^2$.

Theorem~\ref{thm:length} gives the transition between these scales
for any two sums in any finite abelian group. The least separating
quotient determines both the limiting width and the length scale at
each smaller width. The proof tracks the total Fourier mass on the
characters that distinguish the two sums. A counter which retains one
of these characters also gives the lower bound in
Theorem~\ref{thm:shared}. Turning that correlation into a guarantee on
\emph{every} word uses shared randomness. For a fixed success target
of $2/3$ a different, private construction suffices.

\paragraph{An application at a prescribed length.}
The gap between the two budgets can be large even for one Boolean
question. Theorem~\ref{thm:cubic} determines the exact widths for a
family of zero tests already at length $O(p^3\log p)$. The private
width in this application has order $p^2$. The cubic rate in the \emph{width}
from Theorem~\ref{thm:private}(ii) applies here, but gives only a
sufficient length of order $p^6\log p$ by the calculation in
Section~\ref{sec:cubic}. We instead estimate the acceptance probability
at a single carefully chosen nonzero sum. Width here counts states; a width of $K$ needs
$\lceil\log_2 K\rceil$ bits of storage.

\subsection{Comparison with previous work}

Benenson~\cite[Theorem~1]{Benenson} proves simultaneous approximation of all conditional output rows by a public mixture of coset trackers for arbitrary finite groups. In our shared model with $n\ge2$, take $W=K$ and $k=n-2$ in his notation. Initialise from the first letter and combine the last transition and readout into his free final read. Conditional on each sum, the uniform word law is unchanged by a permutation, so we may fix the seed, including the order, and average afterwards. In the abelian case his public mixtures give precisely $\mathcal S_K$ of Section~\ref{sec:model}. Thus the shared limiting characterisation also follows from his result and the implementation below. The private bound instead charges the sum of the indices in one family.

Benenson also gives an entrywise decomposition with residual weight at most $\sqrt K(1-1/(128(6K)^2(K+1)^2))^{n-2}$ and a faster bound on binary vector spaces at widths $K=2^b$~\cite[Theorems~1 and~3]{Benenson}. For finite abelian groups, Theorem~\ref{thm:shared} gives the sharp worst-case scale $K^3$ both for total variation and for the residual weight in an entrywise decomposition. Our argument uses scalar characters and does not establish this rate for nonabelian groups.

Hosseini, Lovett and Yaroslavtsev~\cite[Section~4]{HLY} use randomised quotient sketches for finite abelian groups. Given a one-way broadcast protocol for a total Boolean task with $c$ bits per message, their Theorem~17 yields, under its length hypothesis, a sketch of index at most $E^{O(c)}$ for group exponent $E$, with exponentially small loss in success. For binary vector spaces and at least three players, their Theorem~12 gives a dimension-independent simulation with $O(c^4)$ sketch bits and loss $0.01$. A broadcast player can inspect the earlier transcript, whereas our program retains only its current state. Under this restriction we preserve the exact state budget, including the cost of a private choice, and approximate the entire conditional output channel.

For a path-independent automaton over a binary vector space, Kannan et al.~\cite[Proposition~39]{KMSY} identify reachable states with cosets of a kernel. Kallaugher and Price~\cite[Theorems~2 and~12]{KP} preserve storage in bits for deterministic turnstile algorithms under their stream and task assumptions. Our program may be path-dependent, may use fresh coins at every transition and need only work at one length.

Jiang, Liu and Yu~\cite[Corollary~6.1.7 and Remark~6.2.5]{JLY} treat polynomial-length turnstile streams and discuss nonuniform read-once branching programs. Their public-coin sketch has image size $2^{O(S)}$ for $S$ bits of space, with guarantees depending on the task. Our letters are elements of a finite group, the length is prescribed, and the distinction between $K$ and $K+1$ states is essential. The familiar public/private gap for Equality~\cite{Equality} also applies at a two-part cut of a zero test, by feeding $x$ and $-y$. Such a cut alone does not give the exact multi-step costs proved here.

The promise in Theorem~\ref{thm:length} is \emph{Sum-Distinguish}~\cite[Definition~1]{AKM},
there studied with simultaneous messages. For antipodal totals modulo a
power of two, Buhrman et al.~\cite[Section~3]{BVHT} studied exact broadcast
communication and Galv\~ao and Hardy~\cite{GH} studied exact transmission
along a chain. For uniform even-total words over $\mathbb Z_4$ with one bit
passed along the chain, Trojek et al.~\cite[Task~A, following (3)]{Trojek}
report an optimal classical average success probability of $1/2+2^{-\lceil n/2\rceil}$.
Viola's proofs~\cite[Theorems~29 and~32, full version]{Viola} use pairs of
sum-conditioned laws to bound total communication. The cyclic phase estimator
in \cite[Sections~5.1--5.4]{Phase} attains the optimal single-harmonic
score when the width divides the modulus. For $M/2<K<M$ the
one-step formula there already gives loss
$2(M-K)(1-\cos(\pi/M))/M$ at modulus $M$. A single-step optimum
need not be attained multiplicatively over successive steps, and
bounding each frequency separately can leave a factor depending on the
group order. Here we bound the joint
contribution of all characters separating the promised totals and determine
how long a given number of states suffices.

The sum of prime-power factors also occurs in unary divisibility with
an isolated cutpoint~\cite{MPP,Gram} and in the minimum degree of a
faithful permutation action~\cite{Saunders}. We determine the success
attainable at this threshold, including the effect of repeated factors
of order two.

A letter in this paper is one element of the group, even when that
element is a vector. Reading its coordinates individually can let a
program reuse states at different times. In particular, choosing the
order of binary positions in a Hamming-weight problem~\cite{Cyclic}
is a different resource from permuting whole group letters here.

\section{The quotient characterisation}\label{sec:model}

Let $G$ be a finite abelian group of order $m\ge2$, written additively. The trivial group requires only one state. Fix a nonempty finite output alphabet $Y$ and a width $K\ge1$. A program starts in a fixed state and reads the $n\ge1$ symbols $x_i\in G$ once each in a prescribed order. At each step a stochastic kernel maps the current state and input symbol to a distribution on $K$ states. The final stochastic readout depends only on the last state and, when present, the shared seed. Unused states are allowed. The order and kernels may depend on $n$. Private coins are fresh at each step, so only the state carries information forward.

In the shared model a seed independent of the input selects the entire program, including its order. We take the seed space to be finite, with arbitrary real probabilities. For fixed $n$ this entails no loss: the tables of private programs form a compact set in finite dimensions, and their convex hull is compact. All logarithms are natural unless a base is indicated.

Set $R=\sum_i X_i$ for independent uniform $X_i\in G$. Write $L(r)=\Law(\text{output}\mid R=r)$ and use the metric
\[
 d(L,Q)=\max_{r\in G}\TV(L(r),Q(r)),\qquad
 \TV(a,b)=\tfrac12\sum_{y\in Y}|a(y)-b(y)|.
\]
Thus $d$ compares the average output laws within each sum class. The output law of a program may vary even between words of the same sum.

For a nonempty family $\mathcal T$ of distinct subgroups of $G$, define
\[
 \mathcal C(\mathcal T)=
 \left\{Q(r)=\sum_{H\in\mathcal T}\lambda_H q_H(r+H)
 \ \middle|\ \lambda\in\Delta(\mathcal T),\quad q_H:G/H\to\Delta(Y)\right\}.
\]
Here $\Delta(A)$ is the probability simplex on $A$. To compute the cost of a representation, merge equal kernels and discard terms of weight zero. Put
\[
 \mathcal P_K=\bigcup_{\sum_{H\in\mathcal T}[G:H]\le K}\mathcal C(\mathcal T),
 \qquad
 \mathcal S_K=\mathcal C\big(\{H\le G:[G:H]\le K\}\big).
\]
Each $\mathcal C(\mathcal T)$ is the convex hull of finitely many deterministic quotient readouts. Thus $\mathcal P_K$ is compact and $\mathcal S_K=\operatorname{conv}(\mathcal P_K)$.

\begin{principal}[Exact state budgets]\label{thm:main}
For each positive length and each $Q\in\mathcal P_K$ there is a private program of width $K$ whose output law on every word of sum $r$ is $Q(r)$. The same holds for $Q\in\mathcal S_K$ with a shared seed. Conversely, the conditional channel $L$ of any width-$K$ program lies within $\varepsilon_n$ of the corresponding set. For $K\ge m$ take $\varepsilon_n=0$. For $1\le K<m$ and $n\ge2$ one can take
\begin{equation}\label{eq:uniform}
 \boxed{\displaystyle \varepsilon_n=4K\sqrt{\frac{(K+1)\log K}{2(n-1)}}.}
\end{equation}
Thus, at fixed $G,K,Y$, the limiting sets of conditional channels are
exactly $\mathcal P_K$ and $\mathcal S_K$, respectively.
\end{principal}

The bound at $n=1$ may be taken to be one whenever $K<m$; at width one
the channel is constant at every length. Section~\ref{sec:uniform}
proves~\eqref{eq:uniform}.

\subsection{From channels to programs}
For a promise $\varnothing\ne D\subseteq G$ and target $f:D\to Y$, write
\[
 V(Q)=\min_{r\in D}Q(r)(f(r)),\qquad
 U_K=\max_{Q\in\mathcal P_K} V(Q),\qquad
 W_K=\max_{Q\in\mathcal S_K} V(Q).
\]
For fixed $G,D,f$, both $U_K$ and $W_K$ can be computed by finite optimisation. For each family $\mathcal T$, maximise the least success probability over the nonnegative variables $\lambda_H q_H(c)(y)$, with row sums $\lambda_H$ and $\sum_H\lambda_H=1$. In the private model also maximise over the feasible families.

\begin{corollary}[Eventual widths]\label{cor:eventual}
At length $n$ the optimal worst-input success probabilities lie in $[U_K,U_K+\varepsilon_n]$ for private coins and $[W_K,W_K+\varepsilon_n]$ for shared coins. For each fixed $s\in[0,1]$, the minimum widths for success at least $s$ equal, for all sufficiently large $n$,
\[
 \boxed{\displaystyle
 K_{\priv}(s)=\min_{V(Q)\ge s}\sum_{H\in\mathcal T}[G:H],\qquad
 K_{\pub}(s)=\min_{V(Q)\ge s}\max_{H\in\mathcal T}[G:H].}
\]
Both minima run over representations $Q\in\mathcal C(\mathcal T)$. A redundant representation need not have minimum cost.
\end{corollary}
\begin{proof}
For a private implementation, store $(H,r+H)$ in disjoint sets of states. Sample $H$ and incorporate the first symbol in one transition, then add each successive symbol to the coset. A shared seed can choose $H$ externally and reuse the state names. The full counter for $H=\{0\}$ realises every channel at width $m$. This proves the implementation part of Theorem~\ref{thm:main}.

Conversely, averaging within each sum class preserves a worst-input guarantee, and a change of at most $\varepsilon_n$ in row TV changes any event probability by at most $\varepsilon_n$. At each width below the corresponding minimum the limiting optimum is strictly less than $s$. Since there are only finitely many such widths and $\varepsilon_n\to0$ at each, all fall short of $s$ for sufficiently large $n$. At the minimum, the construction attains the target even in the case of equality.
\end{proof}

Corollary~\ref{cor:eventual} takes $n\to\infty$ with $G$ and $K$ fixed. It does not settle the case of an advantage tending to zero with $n$. For varying groups, the uniform estimate~\eqref{eq:uniform} still gives vanishing error whenever $K^3\log K=o(n)$.

For the promise of two possible sums, Theorem~\ref{thm:length}
determines the length scale even when the shared advantage tends to zero.

\subsection{Uniform exponential rates}
For $\star\in\{\priv,\pub\}$ let $E_\star(K,n)$ be the least $\delta$
such that for every finite abelian group, every nonempty finite output
alphabet and every width-$K$ program in that model, there is a mixture
within the corresponding budget with $d(L,Q)\le\delta$. The approximating
sets are compact, so the infimum works simultaneously in this definition:
for each program the distance to the set is attained. A hard group may
depend on $K$.

\begin{principal}[Shared randomness]\label{thm:shared}
For every $K\ge2$ and $n\ge1$,
\begin{equation}\label{eq:sharederror}
 \frac12\exp\left(-\frac{128n}{K^3}\right)
 \le E_{\pub}(K,n)\le
 \min\left\{1,2\exp\left(-\frac{(n-2)_+}{128K^3}\right)\right\}.
\end{equation}
The lower bound is witnessed by a single deterministic reader on the
cyclic group of order $K+1$ for all positive lengths. Moreover, for
every shared program there is an entrywise decomposition
\begin{equation}\label{eq:positive}
 L=(1-\eta)Q+\eta R,\qquad Q\in\mathcal S_K,\qquad
 \eta=\min\left\{1,4\exp\left(-\frac{(n-3)_+}{128K^3}\right)\right\},
\end{equation}
where $R$ is a channel.
\end{principal}

In~\eqref{eq:positive}, $R$ has probability vectors as rows and no
budget constraint. The weight $\eta$ is the same for every sum.
Equivalently, $L(r)(y)\ge(1-\eta)Q(r)(y)$ simultaneously for all
$r,y$. This implies $d(L,Q)\le\eta$; the converse need not hold.
In fact the cyclic example requires residual weight at least
$\exp(-128n/K^3)$, as the test in Section~\ref{sec:harmonic} shows.

For a distinction at a single length, take a cyclic group of prime order
$m>2$ and $n=1$. A shared two-state program samples an ordered pair of
distinct elements $y,z$ uniformly and outputs $y$ unless the input is
$y$, in which case it outputs $z$. Each row is uniform off its input
and hence at distance $1/m$ from the uniform distribution. Yet every
affordable channel is constant, and the rows of this program have no
common positive mass. Any decomposition as in~\eqref{eq:positive}
therefore has $\eta=1$.

Thus the length needed to guarantee error $\varepsilon\le1/4$ in this
model is $\Theta(K^3\log(1/\varepsilon))$ for $\varepsilon>0$. The
same example gives the lower bound in~\eqref{eq:sharederror} for private
coins, since $\mathcal P_K\subseteq\mathcal S_K$ and the reader does not
use a shared seed.

\paragraph{A free final read.}
To compare directly with Benenson's question~\cite[Section~8]{Benenson}, let $F(K,k)$ be the analogous worst row error for his trackers on finite abelian groups, with $k$ stored updates after initialisation and a free read of the last letter. Then
\[
 E_{\pub}(K,k+2)\le F(K,k)\le E_{\pub}(K,k+1).
\]
The first inequality follows by folding the last transition into the readout as in Section~1. For the second, fix the seed. Apply the shared bound to the first $k+1$ letters with the stored state as output. Replace their conditional state law $P(s)$ by a single $Q\in\mathcal S_K$ for all prefix sums $s$. If $D_a$ is the decoder on last letter $a$, the final law at total $t$ is $m^{-1}\sum_a D_a P(t-a)$, since the last letter is uniform even conditional on $t$. Total variation contracts under each $D_a$, so the error after substitution is at most $\max_s\TV(P(s),Q(s))$. For each kernel, translating the coset by $-a$ and applying $D_a$ changes only the readout. Averaging over $a$ and the seed therefore preserves the shared budget. Thus the same sharp cubic scale holds with a free final read.

Write $\Gd$ for the character group of $G$.
\begin{principal}[Private randomness]\label{thm:private}
Suppose $2\le K<m$ and $n\ge1$. Every private width-$K$ program has
one approximating mixture $Q\in\mathcal P_K$ with the following guarantees.

\smallskip\noindent
\textup{(i)} For every finite abelian group, with
$b=\lfloor (n-3)_+/K\rfloor$,
\begin{equation}\label{eq:private-error}
 d(L,Q)\le 2K\exp\left(-\frac{10^{-6} b}{4K^4}\right).
\end{equation}
\textup{(ii)} Suppose every subgroup of $\Gd$ of order at most $K$ can be
generated by at most five elements. Then for absolute constants $C,c>0$,
\begin{equation}\label{eq:private-cubic}
 d(L,Q)\le CK^2\exp(-cn/K^3).
\end{equation}
The conclusion still holds if, at one specified prime, the primary parts
of these subgroups may require six generators, with all other primary
ranks at most five.
\end{principal}

Here the rank of a finite abelian group is its minimum number of
generators, the maximum of its primary ranks. The restriction in (ii)
concerns only subgroups that individually fit. The two sufficient lengths
for error $0<\varepsilon<1$ are $O(K^5\log(K/\varepsilon))$ in general
and $O(K^3\log(K/\varepsilon))$ under (ii). At moderate error the
entropy cut can still give a shorter length. All these estimates may be
capped at one. A distance minimiser in the compact set $\mathcal P_K$
meets the applicable private bounds simultaneously.

\subsection{The last feasible length for two sums}
Let $a\ne b$ be the two possible totals. The task is to say which one
occurred. For a character $\chi$ write $\ord\chi=|\chi(G)|$ and put
\[
 M=M(a,b)=\min_{\chi(a)\ne\chi(b)}\ord\chi,\qquad
 T(K,M)=\frac{K^2 M}{M-K}\quad(2\le K<M).
\]
This $M$ is the least order of a separating quotient: a character
gives a cyclic quotient, and every quotient distinguishing the two
sums has a character distinguishing their images. Thus for $K<M$
every mixture in $\mathcal S_K$ has identical rows at $a$ and $b$.
At those widths both limiting scores are $1/2$, whereas width $M$ suffices for exact
computation at every length. A one-state program has no advantage.

Write $L_\star(K,\delta)$ for the greatest positive length admitting
success at least $1/2+\delta$ on every promised word. Here $\star$ may
mean private coins, a shared seed with a common order, or a shared seed
which can also choose the order. We suppress $a,b$ in this notation.

\begin{principal}[Two possible sums]\label{thm:length}
Let $2\le K<M$, put $T=T(K,M)$ and let $0<\delta\le1/6$.
Write $U=T\log(1/\delta)$. The maxima below exist. All constants are absolute.

\smallskip\noindent
\textup{(i)} In all three models,
\[
 \frac{T}{4096}\le L_\star(K,1/6)<4096T.
\]
\textup{(ii)} In either shared model,
\[
 \frac{U}{2048}\le L_\star(K,\delta)\le1000U.
\]
\textup{(iii)} With private coins, $L_{\priv}(2,\delta)=2$ if $M>2$.
For $3\le K<M$,
\[
 \max\left\{\frac{T}{4096},\frac{K^2}{256}\log\frac1\delta\right\}
 \le L_{\priv}(K,\delta)\le1000U.
\]
\end{principal}

For $K\le M/2$ the scale $T$ is between $K^2$ and $2K^2$. Thus for
$3\le K\le M/2$ even the dependence on $\delta$ agrees up to constant
factors in all three models. For $K=M-r\ge M/2$, the scale is of
order $M^3/r$. Part~(iii) does not give a matching private bound in
this range for arbitrarily small $\delta$.

\paragraph{Organisation of the proof.}
We first finish Theorem~\ref{thm:main} by an entropy argument.
Sections~\ref{sec:loss} and~\ref{sec:two} prove Theorem~\ref{thm:length}
and identify the part of a channel that is invisible to every affordable
quotient. Section~\ref{sec:harmonic} also proves the lower bound in
Theorem~\ref{thm:shared}. The two upper bounds, proved in
Section~\ref{sec:shared}, also handle groups where the affordable
characters together generate too large a subgroup. They use the same estimate on products of characters.
Section~\ref{sec:private} and Appendix~\ref{sec:weighted} adapt the path
estimate to a single private family. Sections~\ref{sec:zero-test}
and~\ref{sec:cubic} return to exact state counts for zero testing.

\subsection{The entropy bound for finite abelian groups}\label{sec:uniform}
We prove the converse in Theorem~\ref{thm:main}. Compare the entropy cut and translate packing in~\cite[Section~3]{Benenson}. Here disjoint sets of centres bound the sum of the indices. In this proof $d$ on probability vectors denotes total variation. We number letters in reading order.

\paragraph{An entropy cut.}
First fix a private program. Write $U_i$ for its prefix sum, $S_i$ for its state after step $i$ and $V_i=\Law(U_i\mid S_i)$ for the random posterior. Write $R_gv(x)=v(x-g)$. Given $(S_{i-1},X_i,S_i)$ the conditional law of $U_i$ is $R_{X_i}V_{i-1}$, since fresh random coins carry no earlier information. The conditional relative entropy identity therefore gives
\[
 \E D_{\rm KL}(R_{X_i}V_{i-1}\Vert V_i)
 = H(U_i\mid S_i)-H(U_{i-1}\mid S_{i-1}).
\]
Indeed the first entropy comes from averaging the negative log of the exit posterior, and the translated entrance law has unchanged entropy. Sum over $i=2,\ldots,n$. The final entropy is at most $\log m$, while $H(U_1\mid S_1)\ge\log m-\log K$ because $U_1$ is uniform. The sum is at most $\log K$.

Take a step with expected divergence at most $\log K/(n-1)$. Set $V=V_{i-1}$ and let $C$ be the support of $V_i$, of size at most $K$. Pinsker's inequality and independence of $X_i$ from $V$ yield
\begin{equation}\label{cut}
 e(v)^2:=\frac1m\sum_{g\in G}\min_{c\in C}d(R_gv,c)^2,\qquad
 \E e(V)^2\le\frac{\log K}{2(n-1)} .
\end{equation}

\paragraph{Assigning centres.}
For each $v$ in the support of $V$ put $h_v=\sqrt{K+1}\,e(v)$. Call $g$ good when the distance from $R_gv$ to $C$ is at most $h_v$. The fraction of bad translates is strictly less than $1/(K+1)$ by the definition of $e(v)$, since each bad squared distance strictly exceeds the threshold squared. If $e(v)=0$, every translate is good. Assign each good translate to a nearest centre and denote the set of centres used by $A(v)$.

Process the vectors in nondecreasing order of $e(v)$, retaining a vector if its set of centres is disjoint from the previously retained sets. A skipped $v$ shares a centre with an earlier retained $z$, and translation invariance of the metric gives some $a$ with
\begin{equation}\label{skip}
 d(v,R_a z)\le h_v+h_z\le 2h_v .
\end{equation}

\paragraph{A graph on the translates.}
For retained $z$ put $s=|A(z)|$. Join distinct $g,g'$ in $G$ when $d(R_gz,R_{g'}z)\le 2h_z$. The independence number is at most $s$. Indeed, any $s+1$ distinct vertices can be shifted together to good translates. A common uniform random shift has failure probability strictly smaller than $(s+1)/(K+1)\le1$ by the union bound. Two of the shifted vertices then use the same centre and are adjacent. Translation preserves adjacency.

The graph is translation invariant, so the component of zero is a subgroup $H_z$ and the components are its cosets. Choosing one vertex per component gives $[G:H_z]\le s$. The diameter of each component is at most $2s-1$ because alternate vertices of a shortest path form an independent set. Hence, with $p_z$ the average of $R_gz$ over $g\in H_z$,
\[
 d(z,p_z)\le (4s-2)h_z,\qquad
 \sum_{z\ \mathrm{retained}}[G:H_z]\le \sum_{z\ \mathrm{retained}}|A(z)|\le K.
\]
Assign $p_z$ to $z$ and $R_ap_z$ to each skipped vector using~\eqref{skip}. Each assigned law $w_v$ is invariant under its assigned subgroup by commutativity, and $d(v,w_v)\le4K h_v$.

\paragraph{From a cut to every output row.}
For states of positive entrance mass write $\rho_s=\Pr(S_{i-1}=s)$ and $v_s=\Law(U_{i-1}\mid S_{i-1}=s)$, summing only over these states. The suffix starting at $i$ has an independent uniform sum. If $B_s(c)$ is the output law given state $s$ and suffix sum $c$, Bayes' rule yields
\[
 L(r)=\sum_s\rho_s\sum_c v_s(r-c) B_s(c).
\]
Replacing $v_s$ by $w_{v_s}$ gives a channel whose individual terms are constant on their assigned cosets. Combine terms with equal subgroups. For every $r$ the TV error is at most $\E d(V,w_V)\le 4K\sqrt{K+1}\sqrt{\E e(V)^2}$. Equation~\eqref{cut} proves~\eqref{eq:uniform} for a private program. For shared randomness condition first on the seed, then average. The total of the input letters is independent of the seed, and each individual index in a private budget is at most $K$.

\section{Character loss}\label{sec:loss}
Fix a seed and read the letters in the prescribed order. Under independent
uniform letters, condition on a transition out of a given state.
Write $P_v(x)$ for the chance of moving to $v$ on letter $x$,
$p_v=\E P_v(X)$ for the marginal, and $\mu_v$ for the law of $X$
given successor $v$. Ignore null successors. Then
$p_v\mu_v(x)=P_v(x)/m$. Write $\widehat\mu(\chi)=\sum_x\mu(x)\chi(x)$.

\subsection{One row and products of characters}\label{sec:products}
Put $a_v(\chi)=p_v\widehat\mu_v(\chi)$ and define
\[
 R_v=\sum_{\chi\in\Gd}|\widehat\mu_v(\chi)|^2,\qquad
 \Delta_\chi=\sum_v p_v(1-|\widehat\mu_v(\chi)|^2).
\]
Parseval gives $p_v^2 R_v=\E P_v(X)^2\le p_v$. Hence, in each row,
\begin{equation}\label{eq:edge}
 \sum_\chi(1-\Delta_\chi)=\sum_v p_v R_v\le K,
 \qquad \sum_v|a_v(\chi)|\le\sqrt{1-\Delta_\chi},
\end{equation}
where the second inequality is Cauchy--Schwarz. If $X,X'$ are independent
with law $\mu$, then
\[
 1-|\widehat\mu(\chi)|^2=\tfrac12\E|1-\chi(X-X')|^2.
\]
The square root of \emph{any} nonnegative linear combination of such
losses is invariant under inversion and subadditive under multiplication.
Indeed, use $|1-zw|\le|1-z|+|1-w|$ for unit phases and the triangle
inequality in the direct sum of the corresponding $L^2$ spaces. We
will use this both for the average over one row and for the sum over
edges on a path.

\paragraph{Growth of a character set.}
Let $S\subseteq\Gd$ be symmetric and contain the identity. For every
integer $\ell\ge1$,
\begin{equation}\label{eq:products}
 |S^\ell|\ge\min\big\{|\spanof S|,\lceil\ell/3\rceil\,|S|\big\}.
\end{equation}
Indeed, unless $S^\ell$ is the entire subgroup, take a shortest path
from the identity to a character outside $S^\ell$ in the Cayley graph
with generators $S$. The translates of $S$ centred at steps
$0,3,6,\ldots<\ell$ lie in $S^\ell$ and are disjoint, since any two
centres are at distance at least three.

\subsection{Loss above an order threshold}\label{sec:rank-loss}
Let $\mathcal F\subseteq\Gd$ be a nonempty set of characters of orders at least
$M>K\ge2$, and put $T=T(K,M)$. Here $M$ need not be the least
separating order of any pair. Sort the row losses on $\mathcal F$ in
increasing order. For $1\le j\le\min(K,|\mathcal F|)$ take the first
$j$ characters, their inverses and the identity as $S$. Its span has
order at least $M$. For $\ell=\lceil6K/j\rceil$,
\eqref{eq:products} gives $|S^\ell|\ge\min(M,2K)$. The mean loss on
this product set is at least $1-K/|S^\ell|$ by~\eqref{eq:edge}, while
every product has loss at most $\ell^2\Delta_{(j)}$. Since
$\ell\le7K/j$,
\begin{equation}\label{eq:rank-loss}
 \ell^2\Delta_{(j)}\ge\frac{M-K}{2M},\qquad
 \Delta_{(j)}\ge\frac{j^2}{98T}.
\end{equation}

\subsection{Accumulation over states}\label{sec:mass}
Put $n_0=2+\lceil784T\rceil$ and suppose $n\ge n_0$.
Write $U_t$ for the prefix sum and $S_t$ for the state after $t$
letters. Define
\[
 z_{t,u}(\chi)=\E[\chi(U_t)\ind_{\{S_t=u\}}],\qquad
 B_t=\sum_{\chi\in\mathcal F}\sum_u|z_{t,u}(\chi)|.
\]
The order of the losses may differ from row to row. Keeping absolute
values inside the sum lets us use a different ordering for each state.
Reinstate the entering index $u$. The recurrence is
$z_{t+1,v}(\chi)=\sum_u z_{t,u}(\chi)a_{u,v}(\chi)$. By~\eqref{eq:edge}, $B_t$ is nonincreasing. Also $B_2\le K$. Indeed, $\sum_{\chi,u}|z_{1,u}|^2\le1$
by the fixed start and Parseval, while
$\sum_{\chi,u}(\sum_v|a_{u,v}(\chi)|)^2\le K^2$ at step two by
Cauchy--Schwarz and $\sum_{\chi,v}|a_{u,v}(\chi)|^2\le1$ for each $u$.
Apply Cauchy--Schwarz across $(\chi,u)$, obtaining
\[
 B_2\le\left(\sum_{\chi,u}|z_{1,u}(\chi)|^2\right)^{1/2}
 \left(\sum_{\chi,u}\left(\sum_v|a_{u,v}(\chi)|\right)^2\right)^{1/2}\le K.
\]

For $t\ge2$, set $B=B_t>0$ and $j=\lfloor B/2\rfloor+1$. This is admissible
since $B\le\min(K,|\mathcal F|)$ by the state bound and
$|z_{t,u}(\chi)|\le\Pr(S_t=u)$. In each row omit its $j-1$ frequencies of smallest loss.
The total omitted mass is at most $B/2$ by $|z_{t,u}|\le\Pr(S_t=u)$.
By~\eqref{eq:rank-loss} every remaining term loses at least $j^2/(196T)$ of its mass since
$1-\sqrt{1-\Delta}\ge\Delta/2$. Using also $j=1$ with no omissions gives
\[
 B_t-B_{t+1}\ge\max\{B_t^3/(1568T),\, B_t/(196T)\}.
\]

As long as $B_t$ stays positive, the reciprocal square increases by at
least $1/(784T)$ per step, by $(1-x)^{-2}\ge1+2x$ for $0\le x<1$.
Zero is absorbing. Hence $B_{n_0}\le1$.
The linear part of the recurrence then yields
\[
 B_n\le\exp[-(n-n_0)/(196T)]\qquad(n\ge n_0).
\]

\paragraph{From states to arbitrary output alphabets.}
With the convention
$\widehat L(\chi,y)=m^{-1}\sum_r L(r)(y)\chi(r)$,
the fixed-seed channel satisfies
$\widehat L(\chi,y)=\sum_u z_{n,u}(\chi)\Pr(y\mid u)$,
where $\Pr(y\mid u)$ denotes the final readout. Indeed, the total is
uniform. A seed can choose any permutation: uniform words of a given sum
are invariant under that permutation, and conditioning on the sum does
not change the seed law. The triangle inequality therefore gives, even
for the channel after averaging the seed,
\begin{equation}\label{eq:tail}
 \sum_{\chi\in\mathcal F}\sum_y|\widehat L(\chi,y)|
 \le \exp[-(n-n_0)/(196T)]\qquad(n\ge n_0).
\end{equation}
The cubic term in the recurrence reduces the initial mass without
introducing a $\log K$ factor. The linear term determines the subsequent
rate of decay.

\section{Two possible sums}\label{sec:two}
\subsection{The converse}\label{sec:rows}
Take $M=M(a,b)>K\ge2$ and $\mathcal F=\{\chi:\chi(a)\ne\chi(b)\}$.
In the Fourier inversion formula
$L(r)(y)=\sum_\chi\overline{\chi(r)}\widehat L(\chi,y)$, only these
characters contribute to the difference of rows $a,b$. The difference
of the two multipliers has magnitude at most two, which cancels the
factor $1/2$ in total variation. A program with worst-word advantage
$\delta$ must therefore satisfy
\begin{equation}\label{eq:pair}
 2\delta\le\TV(L(a),L(b))\le\exp[-(n-n_0)_+/(196T)],
 \qquad n_0=2+\lceil784T\rceil,
\end{equation}
by~\eqref{eq:tail} and the unit bound for shorter lengths. The
TV estimate in~\cite[Theorem~1]{Benenson} already gives
$n=O(K^3\log K)$ at success $2/3$, since its two approximating rows
coincide. Here the dependence on $M-K$ comes from~\eqref{eq:rank-loss}.

Since $T\ge4$, we have $n_0\le785T$. At success $2/3$ we get
$n\le n_0+196T\log 3<4096T$. At success $1/2+\delta$ we get
$n\le n_0+196T\log(1/(2\delta))\le1000T\log(1/\delta)$
for $0<\delta\le1/6$. These bounds hold even if the seed chooses
the order. One letter can be classified exactly with two states.
Thus all three sets of feasible positive lengths have maxima, without
any assumption about monotonicity. In rounding lower bounds we use
$\max(1,\lfloor x\rfloor)\ge x/2$ for $x\ge0$.

\subsection{A deterministic counter for one character}\label{sec:harmonic}
We first give a construction that does not require a promise. Let
$\chi(x)=\exp(2\pi i\phi(x)/M)$ have any order $M>K\ge2$, so that
$\phi:G\to\Z/M\Z$ is onto. On uniform independent letters, put
$A=\sum_i\phi(X_i)$ and $\zeta=\exp(2\pi i/M)$. We construct a
deterministic width-$K$ program with output $Z$ in a finite subset of
the unit circle for which
\begin{equation}\label{eq:harmonic}
 \left|\E[Z\zeta^{-A}]\right|=\rho^n,\qquad
 \rho\ge \exp(-8\pi^2/T(K,M)).
\end{equation}
The same transition and readout work at every length. Write $x$ for
the representative of a projected letter in $\{0,\ldots,M-1\}$.

For $K\le M/2$, start at zero, add $\lfloor Kx/M\rfloor$ modulo $K$ and output the
corresponding $K$th root of unity. With $h=M/\gcd(M,K)$, the fractional
parts of $Kx/M$ are uniform on the grid of step $1/h$. The phase errors multiply independently,
so the geometric sum for a single letter gives
\[
 \rho=\frac{\sin(\pi/K)}{h\sin(\pi/(Kh))}
 \ge\frac{\sin(\pi/K)}{\pi/K}\ge 1-\frac{\pi^2}{6K^2}.
\]
Use $-\log(1-u)\le2u$ for $0\le u\le1/2$ and $T\le2K^2$.
This gain and the shared shifts below also follow from the cyclic
estimator of~\cite[Section~5.1 and Theorem~5.2]{Phase} on the grid
of size $\operatorname{lcm}(M,K)=Kh$, by embedding the $M$ residues.
When $M=K+1$, the regular grid loses order $K^{-2}$ per letter.
To retain a harmonic for order $K^3$ letters we use a different grid.

For $K>M/2$, write $r=M-K$. In $\Z/M\Z$ omit the $r$ odd residues
$1,3,\ldots,2r-1$. Start at zero and add each projected letter,
subtracting one if the tentative sum is omitted. This uses $K$ states.
Output the root of unity of the final state modulo $M$. The tentative sum at
each step is fresh uniform conditional on the past. The number of corrections
therefore has law $\mathrm{Bin}(n,r/M)$ before conditioning on a sum. Thus
$\rho^2=1-4(r/M)(1-r/M)\sin^2(\pi/M)$. The subtracted quantity $u$ is
at most $3/4$ since $M\ge3$. Hence $-\log\rho\le 2u\le8\pi^2/T$.

\paragraph{An obstruction to approximation.}
For the channel of this program, $\E[Z\zeta^{-A}]$ is the linear test
\[
 \mathcal T_\chi(L)=\frac1m\sum_{s\in G}\overline{\chi(s)}
                          \sum_y y L(s)(y).
\]
Every quotient of index at most $K$ has a kernel containing some $h$
with $\chi(h)\ne1$, since otherwise $\chi$ would factor through that
quotient. Translating $s$ by $h$ shows that the test vanishes on its
readouts and hence on $\mathcal S_K$. Consequently, for every
$Q\in\mathcal S_K$,
\begin{equation}\label{eq:test-lower}
 2d(L,Q)\ge |\mathcal T_\chi(L)-\mathcal T_\chi(Q)|
 \ge \exp(-8\pi^2n/T(K,M)).
\end{equation}
Moreover, if $L=(1-\eta)Q+\eta R$ then
$|\mathcal T_\chi(L)|=\eta|\mathcal T_\chi(R)|\le\eta$. Thus the same
example forces twice the displayed TV lower bound for the residual weight.
Taking $G=\Z/(K+1)\Z$ and a faithful character proves the lower bound
of Theorem~\ref{thm:shared}, since $T(K,K+1)=K^2(K+1)$ and
$8\pi^2<128$. No prime-power hypothesis on $K+1$ is needed.

\subsection{When one quotient suffices}\label{sec:single}
For $K\ge2$ let $A_K=\spanof{\chi:\ord\chi\le K}$ and $N=A_K^\perp$, where the
annihilator is the common kernel. By finite abelian duality,
$[G:N]=|A_K|$ and $N^\perp=A_K$. The subgroup $N$ is the intersection
of all kernels of index at most $K$: their characters have order at
most $K$, and every character of such order supplies a kernel.

Suppose $|A_K|\le K$. Both budget sets are then exactly the channels
constant on cosets of $N$. Indeed, every affordable readout is constant
there, and the single quotient $G/N$ implements any such channel.
If every character has order at most $K$, then $m\le K$ and no
approximation is needed. Otherwise put
\[
 M_* = \min_{\ord\chi>K}\ord\chi,\qquad T_*=T(K,M_*),\qquad
 n_*=2+\lceil784T_*\rceil.
\]
For $n\ge n_*$ and $d_*=\exp[-(n-n_*)/(196T_*)]$ we have
\begin{equation}\label{eq:single}
 d(L,\bar L)\le d_*/2,\qquad
 L=(1-d_*)Q+d_*R,\qquad \bar L,Q\in\mathcal P_K,
\end{equation}
where $\bar L$ averages $L$ over translates by $N$ and $R$ is a channel.
Here $Q$ may differ from $\bar L$.

Indeed, this average deletes the coefficients outside $A_K$. By Fourier
inversion $|L(s)(y)-\bar L(s)(y)|\le b_y$ for every $s$, with
$b_y=\sum_{\ord\chi>K}|\widehat L(\chi,y)|$ and
$\sum_y b_y\le d_*$ by~\eqref{eq:tail}. This proves the distance bound.
For the second assertion, the vector with entries
$(\bar L(s)(y)-b_y)_+$ is constant on each coset, dominated by $L(s)$,
and has mass at least $1-d_*$. Normalising it on each coset gives $Q$;
when its mass is zero use any probability vector. Subtract $(1-d_*)Q$
and normalise the remainder.

Together with~\eqref{eq:test-lower} at $M=M_*$, this proves sharpness
of the scale $T_*$ on this fixed group, for both budgets and both
notions of approximation, taking the worst case over programs and
finite output alphabets. For example, on a cyclic $p$-group of order
greater than $K$, if $p^j\le K<p^{j+1}$, then $|A_K|=p^j$ and
$M_*=p^{j+1}$. By contrast, on $\F_p^2$ at $K=p$, all characters are
affordable individually but $|A_K|=p^2$. At length one the
exact zero test uses two states, yet cannot be such a mixture: every
positive-weight term accepting zero with certainty must also accept a
nonzero kernel element. Thus~\eqref{eq:tail} alone cannot select a
mixture in that example.

\subsection{A guarantee on every word}\label{sec:mask}
Return to the promise $a,b$ and let $M=M(a,b)$. Choose a minimising
character $\chi$ and put $u=\chi(b-a)$. For each prime $p\mid M$ the
character $\chi^p$ has smaller order, so $u^p=1$. Since $u\ne1$, its
order equals every such prime. Hence $M$ is a power of a single prime
$p$. In $\Z/M\Z$ the difference has the form $jM/p$ with
$j\not\equiv0\pmod p$. As in the prime case of~\cite[Lemma~10]{AKM},
rescale the projection. Use a unit congruent to
$\lfloor p/2\rfloor j^{-1}$ modulo $p$ and subtract the new image of
$a$ on the first letter. The two totals are now $0,D$, where
\[
 D=\lfloor p/2\rfloor M/p,\qquad M/3\le D\le M/2.
\]

\paragraph{Shared coins.}
Let $c_n=\E[Z\zeta^{-A}]$ in~\eqref{eq:harmonic}. On any fixed projected
word $x$ with total $s$, add a vector $w$ of independent uniform residues
chosen by the seed. The corrected output
\[
 W=Z(x+w)\,\zeta^{-\sum_i w_i}\,\overline{c_n}/|c_n|
\]
has mean $|c_n|\zeta^s$, since $x+w$ is uniform on the whole product.
The seed fixes both the transition tables and the final phase correction;
the reader stores no mask. Put $v=(1-\zeta^D)/|1-\zeta^D|$ and report
zero with probability $(1+\Re(W\overline v))/2$. The advantages on
the two sums are equal, and each is at least
\[
 \frac{|1-\zeta^D|}{4}\rho^n\ge\frac{\sqrt3}{4}\exp(-8\pi^2 n/T).
\]
Thus every positive length $n\le U/(16\pi^2)$ works since
$\sqrt3/4\ge\sqrt\delta$. Rounding gives at least $U/(32\pi^2)$,
which proves the lower bound in Theorem~\ref{thm:length}(ii).
Together with~\eqref{eq:pair} this also gives the exponential scale of
optimal shared advantage at every length.

\paragraph{Equality of the shared optima.}
The two shared optima agree exactly at each length. They equal
the best average success of a deterministic reader in one fixed order
on a fair choice of total followed by a uniform word of that total.
Averaging gives the upper bound: fix the seed, sample each time-dependent
table entry in advance and relabel positions in reading order. Conversely,
with equal probabilities send $x$ to $x+w$ for a uniform mask of total
zero, or to $-x+w$ for a uniform mask of total $a+b$ and interchange the
answers. Here we use the original letters in $G$. The two branches are
uniform on the original and opposite sum classes, respectively. Each
word therefore attains the average, with no change of order.

\paragraph{Private coins at fixed success.}
When $K\le M/2$, independently round each real $Kx/M$ to its two adjacent
integers with the correct mean, and store their sum modulo $K$. The total
rounding error has mean zero and variance at most $n/4$. Nearest-phase
decoding fails only for absolute error at least $K/6$, with probability
at most $9n/K^2$. This is below $1/3$ for $n\le T/2048$, since $T\le2K^2$.

For $K>M/2$ put $r=M-K$ and use the same omitted residues as in
Section~\ref{sec:harmonic}, but on an omission choose either neighbour
with equal probability. This extends the one-omission construction
of~\cite[Section~6.1]{Cyclic}. Both neighbours are legal, since
$2r<M$. The corrections need not be independent on a fixed word.

Lift the cumulative correction to the integers, starting at zero. For analysis
only, stop it on first reaching absolute value $R=\lceil M/6\rceil$. Write $E_t$
for the stopped walk. Before exit the stored state equals the true projected
prefix sum plus $E_t$ modulo $M$. At time $t$ each live position at which a
correction is due is called active. More precisely, if $s_t$ is the true
projected prefix sum through step $t$, a pre-step site $x$ is active
when $|x|<R$ and $s_t+x$ modulo $M$ is omitted. This is a condition for
analysis only. The counter neither stops nor stores an error register. The true prefix is deterministic, so at most
$r$ live integer positions are active. They are pairwise nonadjacent since the
live interval has fewer than $M$ sites and the omitted residues are nonadjacent.

Let $p_{t,x}$ be the mass just before step $t$ at active site $x$, zero elsewhere.
With $E'_t$ an independent copy driven by the same word, we have
\[
 V=\E E_n^2=\sum_{t,x}p_{t,x},\qquad
 \E |E_n-E'_n|=\sum_{t,x}p_{t,x}^2.
\]
An active step adds one to the conditional second moment. For the second
identity, two copies at the same active site gain one in expected distance.
At distinct sites the order of the two copies cannot reverse in one step.
If their distance is one at most one moves. Hence mean-zero increments
preserve expected distance there. A stopped site cannot be active.

Cauchy--Schwarz, independence and zero mean now give
\[
 V^2\le nr\sum_{t,x}p_{t,x}^2\le nr\sqrt{2V},
 \qquad V\le(2n^2r^2)^{1/3}.
\]
For $n\le T/2048\le M^3/(2048r)$ this is at most $M^2/128$. In the absence of an exit
the actual error has magnitude less than $M/6$, so nearest-residue decoding
is correct. The exit probability is at most $V/R^2\le9/32$. This holds for
every promised word. Rounding now gives $L_\star(K,1/6)\ge T/4096$
in all three models, proving Theorem~\ref{thm:length}(i).

\subsection{Private coins at a varying advantage}\label{sec:strict}
The distinction between conditional and wordwise success is already
visible at width two. We adapt the affine argument and the phase
construction for binary inputs in~\cite[Sections~5.7 and~5.9]{Cyclic}.
For whole letters every translation of the group can occur in a
single step.

\paragraph{Two states.}
Write $d=b-a$ in $G$. Suppose that $n\ge3$ and every promised word
is classified with probability strictly greater than $1/2$. In reading
order, leave the first three letters free and set the others to zero.
Every transition acts affinely on the probability of being in the first
state. Write $f(x)$ for this probability after the first letter, $g(y)$
for the second slope and $h(z)$ for the slope of the third step followed
by the fixed suffix and the readout for answer $a$. Comparing
$(x,y,a-x-y)$ with $(x+d,y,a-x-y)$ gives
\[
 (f(x)-f(x+d))g(y)h(a-x-y)>0 \qquad (x,y\in G).
\]
Put $u(x)=\operatorname{sgn}(f(x)-f(x+d))$ and
$v(y)=\operatorname{sgn}g(y)$. Comparing with the same inequality
at $(0,x+y)$ yields
\[
 \psi(x):=u(x)/u(0)=v(x+y)/v(y).
\]
Taking $y=0$ and substituting back shows that $\psi$ is a character
with values in $\{1,-1\}$. If $\psi(d)=1$, the differences of $f$
around a translation cycle of $d$ all have the same nonzero sign,
although they sum to zero. Thus $\psi$ separates $a,b$, contradicting
$M>2$.

At length two, properly colour each cycle of $x\mapsto x+d$ with
values in $\{0,1/2,1\}$. Use the colour as the probability of the first
state. The last letter $y$ leaves two candidates for the first letter,
$a-y$ and $b-y$, with distinct colours. For the pairs of colours
$(0,1/2),(1/2,1),(0,1)$, respectively, report the higher colour with
probability $1/3+2t/3,\ 2t/3,\ t$ as a function of the incoming
probability $t$. The endpoint values of each affine function specify
the two transition probabilities. This gives success at least $2/3$ on both candidates.

\paragraph{Three or more states.}
Return to the projected totals $0,D$. Store a $K$th root of unity,
initially one. For each projected letter $x$, independently multiply
by a random $K$th root with mean $c\zeta^x$, where $c=\cos(\pi/K)$.
Such a distribution exists since the regular polygon contains the disc
of radius $c$. On each fixed word of sum $s$ the terminal mean is
$c^n\zeta^s$. The directional readout of Section~\ref{sec:mask} gives
advantage at least $(\sqrt3/4)c^n$. Since $c\ge1/2$,
\[
 -\log c\le 2(1-c)\le\pi^2/K^2\le16/K^2.
\]
Even the weaker advantage $\tfrac14\exp(-16n/K^2)$ suffices up to
$n=K^2\log(1/\delta)/128$, since $\log4\le(7/8)\log(1/\delta)$.
Rounding gives the logarithmic term. Since $1/2+\delta\le2/3$,
part~(i) supplies the other term in the maximum.
This proves Theorem~\ref{thm:length}(iii). In particular, if $M>2$ and $n\ge3$,
the least private width giving any positive advantage is three, while a
shared seed needs only two states.

\section{Approximation with a shared seed}\label{sec:shared}

In Section~\ref{sec:single} one quotient sufficed for the entire channel. For
Theorem~\ref{thm:shared} we choose a subgroup separately on each path.
Instead of ordering losses within a row, we order the losses accumulated
along the path. We will use the same choice for both bounds in the theorem.

Fix the seed and number the letters in reading order. Under independent
uniform letters the states form a Markov chain. For an edge $e$ write
$p_e,\mu_e,R_e$ for the marginal transition probability, conditional
letter law and Fourier energy of Section~\ref{sec:products}. Given a
positive state path through any prefix, its letters are independent with
these laws: the joint probability of the path and letters is the product
of the factors $p_e\mu_e(g)$ along the path. For related product
conditioning see~\cite[proof of Theorem~8]{HLY},
\cite[proof of Lemma~6.1.4]{JLY} and~\cite[Section~5]{Benenson}.

For $A\le\Gd$, its annihilator $H=A^\perp$ is the common kernel
of the characters in $A$. By finite abelian duality $[G:H]=|A|$ and
$H^\perp=A$. Convolving a law $v$ with the uniform law $\Un_H$ therefore
retains the coefficients in $A$ and sets the others to zero. Cauchy--Schwarz
and Parseval give
\begin{equation}\label{eq:parseval}
 4\TV(v,v*\Un_H)^2\le m\sum_g|v(g)-(v*\Un_H)(g)|^2
   =\sum_{\chi\notin A}|\widehat v(\chi)|^2.
\end{equation}

\begin{lemma}[Smoothing along state paths]\label{lem:smooth}
Let $K\ge2$. Consider a prefix consisting of the first letter and $t\ge0$
further letters, called the middle letters. Let $v$ be the conditional law
of the prefix sum given its state path. On each path one can choose
$A\le\Gd$ of order at most $K$ using only the middle edges, so that
\[
 \E\,\TV(v,v*\Un_{A^\perp})\le 2\exp\left(-\frac{t}{128K^3}\right).
\]
The expectation uses the ordinary path probabilities.
\end{lemma}

\begin{proof}
On the middle edges put
\[
 \delta_e=\left(1-\frac{R_e}{K+1}\right)_+,\qquad
 D=\sum_e\delta_e,\qquad
 \Delta(\chi)=\sum_e(1-|\widehat\mu_e(\chi)|^2).
\]
The conditional mean of $\delta_e$ in every row is at least $1/(K+1)$
by~\eqref{eq:edge}. On any fixed path, the mean of $\Delta$ over any $K+1$
distinct characters is at least $D$: at each edge their mean squared Fourier
coefficient is at most $\min\{1,R_e/(K+1)\}$.

By Section~\ref{sec:products}, $\sqrt{\Delta}$ is invariant under
inversion and subadditive under multiplication. Take the largest sublevel set $\{\chi:\Delta(\chi)\le u\}$ whose generated
subgroup $A$ has order at most $K$, allowing the empty set. List the
characters outside $A$ in increasing order of $\Delta$, breaking ties
arbitrarily. For the $j$th such character $\chi_j$ put $a=\min\{j,K\}$.
Then $F=\{\chi:\Delta(\chi)\le\Delta(\chi_j)\}$ contains at least $a$
elements and generates a group of order greater than $K$.

For $\ell=3\lfloor K/a\rfloor+1$, equation~\eqref{eq:products}
gives $|F^\ell|>K$ since $(\lfloor K/a\rfloor+1)a>K$.
Each product has loss at most $\ell^2\Delta(\chi_j)$ by
subadditivity of $\sqrt{\Delta}$. Comparing with the mean over $K+1$
characters and using $\ell\le4K/a$ gives
\[
 \Delta(\chi_j)\ge D/\ell^2\ge\lambda_a D,
 \qquad \lambda_a=\frac{a}{16K^2}.
\]

Write $f$ for the first edge. By conditional independence and $z\le e^{z-1}$
applied to each middle factor,
$|\widehat v(\chi)|^2\le |\widehat\mu_f(\chi)|^2 e^{-\Delta(\chi)}$.
For ranks $j\le K$ use $|\widehat\mu_f|\le1$; for the rest sum the squared
first-edge coefficients. Thus
\[
 \sum_{\chi\notin A}|\widehat v(\chi)|^2
 \le\sum_{a=1}^K e^{-\lambda_aD}+R_f e^{-\lambda_KD}.
\]
Since $e^{-z}\le1-z/2$ for $0\le z\le1$, the conditional mean of
$e^{-\lambda_a\delta_e}$ in each row is at most
$\exp(-\lambda_a/(2(K+1)))$. Iterating over the middle edges yields
\[
 \E[e^{-\lambda_a D}\mid f]\le e^{-ax},\qquad x=\frac{t}{64K^3}.
\]
For $x\ge1$, the expected sum of squares outside $A$ is therefore at most
$\sum_{a=1}^K e^{-ax}+Ke^{-Kx}\le3e^{-x}$, by~\eqref{eq:edge}, the
geometric series and $\log K\le K-1$. By~\eqref{eq:parseval} and Jensen's
inequality the mean distance is at most $\sqrt{3e^{-x}}/2\le e^{-x/2}$.
For $x<1$ the asserted bound $2e^{-x/2}$ exceeds one.
\end{proof}

\begin{proof}[Proof of the TV bound in Theorem~\ref{thm:shared}]
Take $n\ge2$ and apply Lemma~\ref{lem:smooth} with
$t=n-2$. The last letter is uniform and independent of the prefix, so the
whole prefix, including its state path, is independent of the total. Let
$B_s(g)$ be the output law from state $s$ on last letter $g$, including
the final transition. Given total $r$, a path ending at $s$ contributes
the row
\[
 \sum_{u\in G}v(u)B_s(r-u)
\]
with its ordinary path weight. Replacing $v$ by $v*\Un_{A^\perp}$ makes
this row depend only on $r+A^\perp$. For every $r$ the change in the row
is at most the TV cost of the replacement, by contraction under the kernel
$u\mapsto B_s(r-u)$. The path and seed weights do not depend on $r$,
even if the seed chooses the reading order. Thus by convexity, the error
in every row of the resulting mixture is bounded by the same mean TV cost.
Merging equal kernels gives one $Q\in\mathcal S_K$ with the claimed error.
The unit bound always holds, and a constant channel suffices for $n=1$.
The lower bound follows from~\eqref{eq:test-lower}.
\end{proof}

\subsection{A common residual weight}\label{sec:minorant}
\begin{proof}[Proof of~\eqref{eq:positive}]
We use the invariant minorant of~\cite[Section~3.3]{Benenson} and the
two initial letters and Fourier subtraction used there for binary
vector spaces~\cite[Section~5]{Benenson}. The rank estimate of
Lemma~\ref{lem:smooth} will control the absolute Fourier tail for
arbitrary finite abelian groups. We seek an invariant subprobability
dominated by each path law. For any such law $v$ and subgroup $A\le\Gd$ put
\[
 b_A(v)=\sum_{\chi\notin A}|\widehat v(\chi)|,\qquad
 w(u)=\big((v*\Un_{A^\perp})(u)-b_A(v)/m\big)_+.
\]
By Fourier inversion $w\le v$ pointwise. It is invariant under $A^\perp$
and has mass at least $1-b_A(v)$. Taking the positive part may change
the Fourier coefficients in $A$, but creates none outside $A$.

Reserve two initial letters with edges $f,g$, then $t=n-3$ middle
letters and one final letter. We may assume $n\ge3$ and
$y=t/(128K^3)\ge1$; otherwise the weight in~\eqref{eq:positive} is one.
Use the subgroup chosen from the middle edges in Lemma~\ref{lem:smooth}.
For the conditional law $v$ of the sum through the middle letters,
\[
 b_A(v)\le\sum_{a=1}^K e^{-\lambda_aD/2}
          +\tfrac12(R_f+R_g)e^{-\lambda_KD/2}.
\]
Indeed, for ranks above $K$ we can now sum the absolute coefficients:
$\sum_\chi|\widehat\mu_f(\chi)\widehat\mu_g(\chi)|\le(R_f+R_g)/2$.
Conditional on the first two edges the estimate of the lemma and
Cauchy--Schwarz give $\E[e^{-\lambda_aD/2}\mid f,g]\le e^{-ay}$.
Each initial edge has mean energy at most $K$ by~\eqref{eq:edge}.
Thus $\E b_A(v)\le\sum_{a=1}^K e^{-ay}+Ke^{-Ky}\le3e^{-y}$.

Use $w$ in place of $v$ in the final-letter formula. This gives a
subchannel dominated by $L$ whose row mass $s$ is the mean mass of $w$,
independent of the total even after mixing over seeds. In particular
$s\ge 1-\eta$. For $s>0$, discard zero masses, normalise each remaining
path law and weight the paths in proportion to their original weights
times their retained masses. This gives $Q\in\mathcal S_K$ with
$L\ge sQ$. Subtract $(1-\eta)Q$ and divide by $\eta$ to obtain $R$.
If $\eta=1$, use any constant $Q$ and take $R=L$.
\end{proof}

The free-final-read comparison of Section~\ref{sec:model} also holds for
the least uniform residual weight in place of the TV error. Folding the
last letter is unchanged. In the other direction, apply the final decoder
to both channels in the prefix decomposition and average over the last
letter and the seed. These operations preserve the common weight and
keep the first channel in $\mathcal S_K$. Thus the cubic scale holds
under either last-letter convention.

\section{A common family for private coins}\label{sec:private}

Fix a private program of width $2\le K<m$. Lemma~\ref{lem:smooth} controls
the mean error when we choose a subgroup separately on each state path. The
groups chosen on different paths may together cost more than $K$. To meet the
private budget we shall cover several lists of characters simultaneously.
It suffices to cover $K^2$ lists at a time, because we can compress the joint
law of state and sum \emph{after} smoothing.

Write $t=(n-3)_+$, $b=\lfloor t/K\rfloor$ and $\gamma=10^{-6}$. For $b<6K$
the bound in Theorem~\ref{thm:private}(i) follows from $\TV\le1$, using a
constant channel. Henceforth $b\ge6K$. Reserve the first, penultimate and last
letters. The $t$ middle transitions run from position $2$ through $n-2$ in
reading order. All path probabilities are for the ordinary process on independent
uniform letters unless a change of law is specified.

\subsection{Disagreement on an edge}

A family of dual subgroups is affordable if the sum of their orders is at most
$K$. It covers a list $F$ of characters if one member contains
$A(F)=\spanof{F}$. For a dual subgroup $A$ and an edge $e$ put
\[
 b_e(A)=\mathbb P\{X-X'\notin A^\perp\},\qquad X,X'\text{ independent with law }\mu_e.
\]
For any generating list $F$ of $A$ this is the probability of disagreement on
at least one of its characters. For $d\ge2$ distinct $d$th roots of unity are at distance
at least $2\sin(\pi/d)\ge4/d$. Since $\E|\chi(X)-\chi(X')|^2=2(1-|\widehat\mu_e(\chi)|^2)$,
\begin{equation}\label{eq:disagreement}
 b_e(A)\le \frac18\sum_{\chi\in F}\operatorname{ord}(\chi)^2
                 (1-|\widehat\mu_e(\chi)|^2).
\end{equation}
For an ordinary transition row $p$ and a set $V$ of successors we also have
\begin{equation}\label{eq:guess}
 p(V)\le \frac{|V|}{|A|}+\E_p b_e(A).
\end{equation}
Indeed the coset of the letter modulo $A^\perp$ is uniform on $|A|$ values.
Guess it from the successor by drawing a second conditional letter. The
probability of a correct guess with successor in $V$ is at least
$p(V)-\E_p b_e(A)$, and each successor contributes at most $1/|A|$. If $A$ is
generated by several subgroups, the sum of their disagreements bounds $b_e(A)$ by
the union bound.

Call $F$ a witness if it generates a group of order at most $K$ and is
nonempty and irredundant: no proper sublist generates the same group.
Each generator at least doubles the order in any ordering. Thus
$\ell=|F|\le q=\lfloor\log_2 K\rfloor$. Placing each generator first in turn
shows that its order is at most $K/2^{\ell-1}$, so
\[
 \sum_{\chi\in F}\operatorname{ord}(\chi)^2
 \le \ell K^2/4^{\ell-1}\le K^2.
\]
Write $M(F)=\sum_e b_e(A(F))$ on the middle path. By~\eqref{eq:disagreement}
and $1-a^2\le-2\log a$ for $0<a\le1$,
\begin{equation}\label{eq:witness-loss}
 M(F)\le \frac{K^2}{4}\max_{\chi\in F}\left(-\log\prod_e|\widehat\mu_e(\chi)|\right),
\end{equation}
with $-\log 0=+\infty$. Call a witness \emph{cheap} if
\begin{equation}\label{eq:cheap}
 Z(F):=\max_s\E_s\exp(-M(F)/K)>\exp(-\gamma b/K^3),
\end{equation}
where $s$ ranges over starting states for the middle path.

\subsection{Coupling trajectories with a common reference}

We shall run one ordinary trajectory from each occupied state over a block
of transitions. Several witnesses may start there, each requiring a different
change of law. The following estimate counts the extra trajectories, not the
number of witnesses that change trajectory.

\begin{lemma}\label{lem:race}
Let $p,r_1,\ldots,r_a$ be laws on a finite set with $a\ge1$ and $r_i\ll p$.
Put
$D=\sum_i\KL(r_i\|p)$. There is a coupling of $X\sim p$ and $X_i\sim r_i$
such that
\[
 \E\big|\{X_1,\ldots,X_a\}\setminus\{X\}\big|\le9\sqrt D+128D.
\]
\end{lemma}
\begin{proof}
For $r\ll p$, applying $-\log z\ge1-z$ to $z=\sqrt{p(x)/r(x)}$ on the
support of $r$ gives
\[
 \sum_x(\sqrt{p(x)}-\sqrt{r(x)})^2\le\KL(r\|p).
\]
First suppose $D\le1/16$. Write $m_-,m_+$ for the pointwise minimum and
maximum of all the laws, including $p$. The function
$h=\max_i|\sqrt{r_i}-\sqrt p|$ satisfies $\sum_x h(x)^2\le D$. Expanding the
squares and using Cauchy--Schwarz gives
\[
 \sum_x m_-(x)\ge1-2\sqrt D,\qquad
 \sum_x m_+(x)\le1+2\sqrt D+D.
\]
Draw independent exponential variables $E_x$ of mean one. For each law $r$
select the minimiser of $E_x/r(x)$, with division by zero interpreted as
$+\infty$. These clocks have rates $r(x)$, so the selection has law $r$.
If any law selects $x$ then
$E_x/m_+(x)\le\min_{y\ne x} E_y/m_-(y)$. For $m_+(x)>0$ the latter
inequality holds with probability
\[
 \frac{m_+(x)}{m_+(x)+\sum_{y\ne x}m_-(y)}\le\frac{m_+(x)}{\sum_y m_-(y)}.
\]
Summing and subtracting one for the selection under $p$ bounds the expected
number of extras by $(4\sqrt D+D)/(1-2\sqrt D)\le9\sqrt D$.

For $D>1/16$ handle each law of divergence above $1/16$ separately, at cost
at most one each. Pack the rest consecutively into groups of total divergence
at most $1/16$, starting a new group only when the next law would exceed
this bound. Adjacent groups together exceed $1/16$, so there are at most
$32D+1$ groups. Couple each to the same $X$ by sampling conditionally on its
$p$-selection being $X$. The total expected cost is at most
$16D+(9/4)(32D+1)\le128D$.
\end{proof}

The same Hellinger bound gives the comparison
\begin{equation}\label{eq:row-change}
 \E_p h\le2\E_r h+2\KL(r\|p)\qquad(0\le h\le1),
\end{equation}
which follows from $p\le2r+2(\sqrt p-\sqrt r)^2$ pointwise.

\subsection{A simultaneous cover}

\begin{lemma}\label{lem:cover}
If $b\ge6K$, every collection of at most $K^2$ cheap witnesses has an
affordable cover.
\end{lemma}
\begin{proof}
Suppose $F_1,\ldots,F_a$ form a counterexample, and set $A_i=A(F_i)$.
For label $i$ let $P_i$ be the ordinary middle path law from a maximising
start in~\eqref{eq:cheap}. Tilt this law on the entire path by setting
\[
 \frac{dQ_i}{dP_i}=\frac{\exp(-M(F_i)/K)}{Z(F_i)},\qquad
 D_i=\KL(Q_i\|P_i),\qquad B_i=\E_{Q_i} M(F_i).
\]
Taking logarithms and expectations gives
\begin{equation}\label{eq:tilt-budget}
 \sum_i(D_i+B_i/K)=-\sum_i\log Z(F_i)<\gamma b/K,
\end{equation}
since $a\le K^2$. We shall couple these tilted laws so that the number of
occupied states decreases by more than $K$ in expectation, a contradiction.

\paragraph{Block marginals.}
Use the first $b$ blocks of $K$ transitions each. Given all coupled histories
through the start of a block, prescribe for label $i$ the block law under
$Q_i$ conditional on \emph{its own} history. This uses the marginal on complete blocks,
integrating out any incomplete final block. Each label therefore retains
its prescribed path marginal. Its conditional block law is absolutely
continuous with respect to the ordinary law from its current state.
Let $D_j^*$ be the expected sum over labels of the divergences of these
conditional block laws from their ordinary counterparts in block $j$, and
$B_j^*$ the sum of their expected disagreement costs. The chain rule for
relative entropy gives
\[
 \sum_j D_j^*\le\sum_i D_i,\qquad \sum_j B_j^*\le\sum_i B_i.
\]
Only the nonnegative contributions of the remainder have been discarded.
The chain rule within a block likewise uses each label's own successive
prefixes, not the joint history of the coupling.

\paragraph{Ordinary reference paths.}
Given the starting configuration of a block, run an ordinary path from each
distinct state, carrying all labels there. Paths that meet stay together.
We specify how to couple the ordinary rows up to the first merger. At a step
let $u_i$ be the current state of label $i$, let $p_u$ denote the ordinary
row at $u$, and put
\[
 s_u=\big|\spanof{A_i:u_i=u}\big|,\qquad
 c=\sum_i\E_{p_{u_i}} b_e(A_i).
\]
The sum of $s_u$ over occupied states exceeds $K$, since the groups in this
sum cover the witnesses. When $c\le1/(2K)$ we can arrange a merger with
conditional probability at least $1/(4K)$, as follows.

By~\eqref{eq:guess} on all successors, $s_u>K$ would imply
$c\ge1-K/s_u\ge1/(K+1)$. Thus every $s_u\le K$. Assign each successor $v$ to
an occupied row maximising $p_u(v)$. Some row $u$ owns fewer than $s_u$
successors. By~\eqref{eq:guess} on its owned set, its nonowned mass is at
least $1/s_u-c\ge1/(2K)$. At each $v$ pair equal amounts of mass from
distinct rows until at most one row has residual mass there. This
residual is at most the largest entry at $v$, so the total paired mass,
counting each pair once, is at least half the total nonowned mass.

If the pair masses sum to more than one, scale them proportionally to sum to
one. Select at most one pair with the resulting probabilities and force its
two rows to its successor. For each row not forced, draw from that row after
subtracting its allocated masses and normalising. A row forced with probability one needs no such draw. This preserves the
marginals and forces a merger with probability at least $1/(4K)$. At other
steps any coupling preserving the rows and keeping equal states together
suffices.

\paragraph{Passing to the tilted paths.}
For each occupied starting state, couple its prescribed block laws to the
ordinary path there by Lemma~\ref{lem:race}. More precisely, given the
reference paths, draw the tilted trajectories at each start from the
conditional distribution in that lemma given its reference trajectory.
This preserves the dependence among the ordinary paths. The estimate of the
lemma applies after averaging over the reference trajectory. Let $X_j$ be the
total number of extra trajectories, counted separately at each start, and put
$x_j=\E X_j$. Cauchy--Schwarz over the starting states (at most $K$ of them)
and Jensen's inequality give
\[
 x_j\le9\sqrt{K D_j^*}+128D_j^*.
\]
Let $T_j$ count occupied tilted states at block entry, $T_{j+1}$ at exit,
and let $R_j$ be the probability of at least one ordinary merger in the block.
Each extra trajectory adds at most one state to the ordinary endpoints, so
\[
 \E(T_j-T_{j+1})\ge R_j-x_j.
\]

\paragraph{Merger probability.}
Evaluate $c$ instead at the tilted positions, still using ordinary rows.
By~\eqref{eq:row-change} applied to each label's conditional next edge, the
expected sum of these costs over the block is at most $2(B_j^*+D_j^*)$.
Thus the expected number of steps with this cost above $1/(2K)$ is at most
$4K(B_j^*+D_j^*)$. When there is no ordinary merger and $X_j=0$, the two
systems agree throughout. On this event every step except those of high cost is an
opportunity for a merger. Since $\mathbb P(X_j>0)\le x_j$, the number $N_j$
of ordinary steps with $c\le1/(2K)$ and no \emph{earlier} merger satisfies
\[
 \E N_j\ge K(1-R_j-x_j)-4K(B_j^*+D_j^*).
\]
Whether a step counts is known from the ordinary history before it. Summing
the probabilities of a first merger at such steps, without conditioning on
agreement with the tilted paths, gives $R_j\ge\E N_j/(4K)$. Consequently
\[
 R_j\ge\frac{1-x_j-4(B_j^*+D_j^*)}{5}.
\]
By~\eqref{eq:tilt-budget}, $\sum_j(B_j^*+D_j^*)\le\gamma b$ and
$\sum_j x_j\le b(9\sqrt\gamma+128\gamma/K)$ by Cauchy--Schwarz. Thus
\[
 \E(T_1-T_{b+1})\ge
 \frac b5\big[1-6(9\sqrt\gamma+128\gamma/K)-4\gamma\big]>b/6.
\]
This contradicts $T_1\le K$ and $b\ge6K$.
\end{proof}

\subsection{Smoothing before compression}

\begin{proof}[Proof of Theorem~\ref{thm:private}(i)]
Let $U$ be the union of $A(F)$ over cheap witnesses, with the identity added.
Then $|U|\le K$. Otherwise select $K+1$ distinct elements of $U$ and choose a
cheap witness for each nonidentity element. As $K+1\le K^2$, Lemma~\ref{lem:cover}
gives an affordable cover whose union contains all these elements, which is
impossible. We do not yet have a common cover for all cheap witnesses.

On a positive path through the first edge $f$ and the $t$ middle edges, let
$v$ be the conditional sum law and $A$ the subgroup of order at most $K$
from Lemma~\ref{lem:smooth}. Put
\[
 z=\max_{\substack{F\subseteq A\\ F\text{ a noncheap witness}}}
          \min_{\chi\in F}|\widehat v(\chi)|,\qquad
 C=\spanof{\chi\in A:|\widehat v(\chi)|>z},
\]
where an empty maximum is zero. If $C$ is nontrivial, an irredundant sublist
of these generators spanning $C$ must be cheap by the strict inequality.
In particular $C\subseteq U$.

\paragraph{Bounding the threshold.}
If $z>0$, take a maximising witness $F$ of length $\ell$. For each of its
characters, both the first-edge magnitude and the product of the middle
magnitudes are at least $z$, since their product is $|\widehat v(\chi)|$.
The product of the squared first-edge magnitudes is at least $z^{2\ell}$,
and by~\eqref{eq:witness-loss}, $\exp(-M(F)/K)\ge z^{K/4}\ge z^{2K}$. Hence
for all $z$, including zero,
\[
 z^{2q+2K}\le\sum_{F\text{ noncheap}}
 \left(\prod_{\chi\in F}|\widehat\mu_f(\chi)|^2\right)\exp(-M(F)/K),
\]
where we sum over all ordered noncheap witnesses, dropping the restriction
$F\subseteq A$. Now condition on $f$. The conditional mean of each fixed
middle factor is at most $\exp(-\gamma b/K^3)$ by~\eqref{eq:cheap}.
For length $\ell$ the first-edge products sum to at most $R_f^\ell$ by
allowing arbitrary tuples. Since $R_f\ge1$,
\[
 \E[z^{2q+2K}\mid f]\le qR_f^q\exp(-\gamma b/K^3).
\]
Take the $(2q+2K)$th root before averaging over $f$. Jensen's inequality and
$\E R_f\le K$ give
\[
 \E z\le(qK^q)^{1/(2q+2K)}\exp\left(-\frac{\gamma b}{K^3(2q+2K)}\right)
 \le\sqrt K\exp\left(-\frac{\gamma b}{4K^4}\right),
\]
using $q\le K$ and $q\le K^K$.

\paragraph{The penultimate edge.}
By path factorisation the conditional sum law after this edge $e$ is
$v*\mu_e$. Smooth it by
$\Un_{C^\perp}$. The mean cost of first smoothing by $\Un_{A^\perp}$ is at
most $2\exp(-t/(128K^3))$ by Lemma~\ref{lem:smooth} and contraction under
convolution with $\mu_e$. The further change erases only coefficients in
$A\setminus C$. By Parseval and Cauchy--Schwarz its TV cost is at most
\[
 \frac12\left(\sum_{\chi\in A\setminus C}
 |\widehat v(\chi)|^2|\widehat\mu_e(\chi)|^2\right)^{1/2}
 \le\frac12 z\sqrt{R_e}.
\]
Since $z$ was chosen before $e$, the mean of this bound is at most
$\sqrt K\,\E z/2$. With the original path weights, the TV error for the joint
law of the penultimate state and the sum so far is therefore at most
\[
 2\exp\left(-\frac{t}{128K^3}\right)+\frac K2\exp\left(-\frac{\gamma b}{4K^4}\right)
 \le 2K\exp\left(-\frac{\gamma b}{4K^4}\right),
\]
since $t\ge Kb$ and $K\ge2$.

\paragraph{A single private mixture.}
Each smoothed joint array $\delta_s\otimes w$, with $s$ the penultimate
state and $w=v*\mu_e*\Un_{C^\perp}$, has Fourier support in $U$ in the sum
coordinate. As $U$ is closed under inversion, a conjugate pair contributes two
real coordinates and a self-conjugate character one. The arrays have mass one,
so they lie in an affine space of dimension at most $K|U|-1\le K^2-1$.
By Carath\'eodory's theorem~\cite{rock}, the smoothed joint law is exactly a
convex combination of at most $K^2$ of these arrays.

Retain one path per array and one cheap witness for each nontrivial $C$.
Lemma~\ref{lem:cover} now supplies an affordable family covering all the
retained groups $C$. Trivial groups are covered automatically; if all are
trivial use just the trivial dual group. Assign each array to a family member
$J\supseteq C$. Let $B_s(g)$ be the output law from state $s$ on last
letter $g$. Since $J^\perp\subseteq C^\perp$, the readout
$\sum_x w(x)B_s(r-x)$ depends only on $r+J^\perp$. Grouping equal kernels
with the new convex weights gives one $Q\in\mathcal P_K$ for all rows,
since $[G:J^\perp]=|J|$. The uniform final letter makes the prefix independent
of the total, so the same last-letter kernel applied to the original joint
law gives $L(r)$. Contraction bounds every row error by the joint error above.
\end{proof}

\section{Testing whether the sum is zero}\label{sec:zero-test}

Let \(G\) be a finite abelian group of order \(m>1\). The target is one at zero and zero elsewhere, with every sum promised. For a nonempty family
\(\mathcal T\) of subgroups define the minimum worst-case collision probability
\[
  \rho(\mathcal T)=
  \min_{\lambda\in\Delta(\mathcal T)}
  \max_{0\ne x\in G}\ \sum_{H\in\mathcal T:\,x\in H}\lambda_H .
\]
The maximum may be restricted to elements of prime order. Indeed, every
nonzero \(x\) has a multiple of prime order in every subgroup containing \(x\).

\begin{proposition}\label{prop:zero-game}
The optimal success using \(\mathcal T\) is \(1/(1+\rho(\mathcal T))\).
In particular it exceeds \(1/2\) exactly when
\(\bigcap_{H\in\mathcal T}H=\{0\}\).
\end{proposition}
\begin{proof}
Always rejecting off the zero coset can only help. Let \(a_H\) be the
probability of choosing \(H\) and accepting on input sum zero, and put
\(a=\sum_H a_H\). If \(a>0\), the distribution \(a_H/a\) gives a nonzero
sum accepted with probability at least \(a\rho(\mathcal T)\). Thus success
is at most \(\min\{a,1-a\rho(\mathcal T)\}\), also valid for \(a=0\).
Choosing a minimising distribution and accepting on the zero coset with
probability \(a=1/(1+\rho(\mathcal T))\) attains the bound. A common
nonzero element forces collision probability one. Otherwise uniform
weights give collision probability strictly below one.
\end{proof}

By Corollary~\ref{cor:eventual}, for a prescribed \(s\in(1/2,1]\) the eventual
minimum widths \(K_{\rm priv}(s)\) and \(K_{\rm share}(s)\) are the least
\(K\) with \(U_K\ge s\) and \(W_K\ge s\), respectively. Equality suffices
by exact realisation, and there are only finitely many smaller widths.
All eventual statements fix the group and target before taking the length
to infinity.

\begin{theorem}\label{thm:zero-threshold}
Write \(G\cong\bigoplus_{i=1}^b C_{q_i}\) with prime powers \(q_i>1\),
allowing repetitions. The least widths admitting some fixed positive
advantage over \(1/2\) uniformly over all lengths are \(S=\sum_i q_i\) privately and
\(\max_i q_i\) with a shared seed. At the private threshold,
\[
  U_S=\frac{h}{2h-1},\qquad
  h=b-\left\lfloor\frac{\#\{i:q_i=2\}}2\right\rfloor .
\]
\end{theorem}
\begin{proof}
Trivial intersection means the diagonal map
\(G\to B=\prod_{H\in\mathcal T}G/H\) is injective. Equivalently the action
on the disjoint union of the coset spaces is faithful. Its minimum degree
is the classical abelian permutation degree~\cite{Saunders}. The replacement argument of~\cite[Lemma~3.4]{EST} also exhibits equality when an orbit of size four splits into two orbits of size two. We include the cost argument to determine the weights needed for the success formula.

For every prime \(p\) and \(j\ge1\), the dimension of
\((p^{j-1}G)[p]\) over \(\mathbb F_p\) counts the elementary divisors
divisible by \(p^j\), where \(A[p]=\{x\in A:px=0\}\).
An embedding bounds these dimensions by the corresponding ones for \(B\).
Hence for each prime the descending list of exponents for \(G\) is
coordinatewise bounded by that for \(B\), padding with zeros. Both the
largest elementary divisor and their sum can only increase. Each quotient
has order at least the sum of its elementary divisors, since a product of
integers at least two dominates their sum. This proves both lower bounds.
Coordinate projections attain them.

At cost \(S\), equality forces identical elementary divisors for \(G\)
and \(B\), so the embedding is onto. Each quotient is cyclic of prime-power
order or \(C_2^2\), since \(2\cdot2=2+2\) is the only equality with
multiple factors. Thus there are at least \(h\) quotients. A sum supported
only on a least-weight coordinate of \(B\) collides with probability at
least \(1-1/h\). Pairing as many order-two factors as possible and
weighting the resulting \(h\) projections equally gives equality.
Apply Proposition~\ref{prop:zero-game}.
\end{proof}

For example, in odd binary dimension $d\ge3$ the private threshold is
$2d$. Equality in the cost argument permits only quotients of ranks one
and two. To attain the best threshold score one must pair all but one of
the order-two factors, so both ranks are necessary. Here the joint quotient map is onto by equality in the cost
argument. It need not be onto at larger budgets.

\subsection{Vector spaces and equal prime-power factors}

The shared collision bound below is the balanced-partition bound from fingerprinting~\cite[Theorem~4]{Horn} on $p^d$ messages with $p^r$ labels. We show why an arbitrary admissible quotient has at most this many labels on the elements killed by $p$, and why the bound is attainable within the quotient model. The private argument uses a weighted version of the Singleton bound and the extended Reed--Solomon construction. For the connection between codes, universal hashing and one-sided Equality see~\cite[Section~3]{Stinson} and~\cite[Facts~20, 27 and Corollary~31]{Jacobs}.

\begin{theorem}\label{thm:zero-curves}
For \(G=(C_{p^e})^d\), with \(p\) prime and \(e,d\ge1\), put
\(r=\min\{d,\lfloor\log_{p^e}K\rfloor\}\). Then
\[
  W_K=\frac{p^d-1}{p^d+p^{d-r}-2}.
\]
For \(K<p^{2e}\), put \(\ell=\lfloor K/p^e\rfloor\), replacing \(\ell\)
by \(\min\{\ell,p+1\}\) if \(d=2\). If \(\ell\le p+1\), then
\[
  U_K=\begin{cases}
    1/2 & \ell<d,\\
    \ell/(\ell+d-1) & \ell\ge d .
  \end{cases}
\]
\end{theorem}
\begin{proof}
On \(V=G[p]=p^{e-1}G\cong\mathbb F_p^d\), the quotient map to \(Q=G/H\)
has image \(p^{e-1}Q\). Each dimension of this image requires a cyclic
factor of order \(p^e\) in \(Q\), so the rank is at most \(r\).
Averaging over \(V\setminus\{0\}\) gives collision probability at least
\((p^{d-r}-1)/(p^d-1)\). Project onto \(r\) coordinates after a uniform
random change of basis over \(\mathbb Z/p^e\mathbb Z\). Every invertible
matrix modulo \(p\) lifts to an invertible matrix since its determinant
is a unit. Thus the collision probability is constant on the nonzero
vectors of \(V\) and attains the average. These vectors exhaust the
prime-order elements.

For \(K<p^{2e}\) each quotient has rank at most one on \(V\), and at
most \(\lfloor K/p^e\rfloor\) have rank one. Coincident hyperplanes
in \(V\) may combine their weights, leaving at most \(p+1\) choices
when \(d=2\). Rank-zero quotients collide on all of \(V\)
and may transfer their mass to any rank-one quotient present. Fewer than
\(d\) hyperplanes in \(V\) have nontrivial intersection. Otherwise the
\(d-1\) heaviest hyperplanes share a nonzero vector and carry total
weight at least \((d-1)/\ell\). For equality when \(d\le\ell\le p+1\),
view vectors in \(G\) as coefficient lists of polynomials of degree
less than \(d\) over \(\mathbb Z/p^e\mathbb Z\). Sample uniformly among
evaluations at \(\ell\) points distinct modulo \(p\), allowing the
coefficient of degree \(d-1\) as evaluation at infinity. Restricted to
\(V\cong\mathbb F_p^d\), these maps evaluate polynomials over the field,
where a nonzero polynomial has at most \(d-1\) roots counting infinity
as one root if its degree is below \(d-1\).
\end{proof}

This gives the entire private curve when \(e=1\) and \(K<p^2\), and
also for \(d=2\) at every width since \(K\ge p^{2e}\) then permits
the identity quotient.
For arbitrary \(K\ge p\) on \(\mathbb F_p^d\), an exact finite formula is
\(U_K=1/(1+t_*)\), where \(t_*\) minimises \(t\) under the constraints
\[
 \begin{gathered}
 \sum_{H<G}p^{\operatorname{codim}H}z_H\le K,\qquad
 \sum_{H<G}w_H=1,\qquad 0\le w_H\le z_H\in\{0,1\},\\
 \sum_{H\supseteq L}w_H\le t \quad(\dim L=1).
 \end{gathered}
\]
Here \(H\) ranges over proper subspaces. The binary variables select the
support and each line gives one collision constraint. Mass on the whole group can be transferred to any selected proper subspace without increasing collisions. If there is none, one hyperplane is affordable since $K\ge p$.

\begin{corollary}\label{cor:zero-gap}
On \(\mathbb F_p^d\), let \(d\ge2\), \(1/2<s<1\),
\(\delta=(1-s)/s\) and \(\ell_*=\lceil(d-1)/\delta\rceil\).
If \(\ell_*<p\), then
\[
 K_{\rm priv}(s)=p\ell_*,\qquad K_{\rm share}(s)=p.
\]
In particular \(s=2/3\) and \(d=(p+1)/2\) for any odd prime \(p\)
give widths \(p(p-1)\) and \(p\). Separately, for fixed \(p,s\) as \(d\) grows,
the widths are \(\Theta_{p,s}(d)\) and \(O_{p,s}(1)\), respectively.
\end{corollary}
\begin{proof}
The private formula follows by solving the inequality in
Theorem~\ref{thm:zero-curves}. At shared width \(p\) the collision
probability is \((p^{d-1}-1)/(p^d-1)<1/p<\delta\).

For the growth bounds, choose $N$ independent uniform linear maps into $\mathbb F_p^a$. For $x\ne0$, let $Z_x$ count the maps killing $x$. Evaluation at $x$ is surjective, so for $u>1$
\[
 \E\sum_{x\ne0}u^{Z_x}
 =(p^d-1)\left(1+\frac{u-1}{p^a}\right)^N.
\]
If the right side is at most $u^k$, some list has $Z_x\le k$ for every $x\ne0$. Choosing a map uniformly and accepting a local zero with probability $s$ works whenever $s(N+k)\le N$. This costs $Np^a$ states privately and $p^a$ with a shared seed.

Take $b=\lceil s/(1-s)\rceil$, $a=b+1$, $N=bd$, $k=d$, $u=p2^b$. Then $u\le p^a$, so the expectation is at most $p^d2^{bd}=u^k$. Theorem~\ref{thm:zero-threshold} gives the private lower bound $pd$. For $p=2$ and $s=2/3$ take $a=2$, $N=8d$, $k=4d$, $u=3$, using $2(3/2)^8\le3^4$. This yields
$2d\le K_{\rm priv}(2/3)\le32d$, while Theorem~\ref{thm:zero-curves} gives $K_{\rm share}(2/3)=2$.
\end{proof}

\section{A separation at a prescribed length}\label{sec:cubic}

The private and shared budgets in Corollary~\ref{cor:zero-gap} are
attainable for every positive length. We now ask how many letters force
these budgets to be necessary. For an odd prime $p$ consider the private
width $k=p(p-1)-1$ on $\F_p^{(p+1)/2}$.
Since $k<p^2$, every affordable dual subgroup has rank at most one.
Theorem~\ref{thm:zero-curves} gives
\[
 U_k=\frac{2(p-2)}{3p-5}=\frac23-\frac{2}{3(3p-5)}.
\]
Applying Theorem~\ref{thm:private}(ii) with an error below this gap
gives a sufficient length of order $k^3\log p=O(p^6\log p)$.
For a shorter length we estimate just one acceptance probability, at
a sum chosen after seeing the program.

\begin{theorem}[Zero testing at cubic length up to a logarithm]\label{thm:cubic}
Let $p$ be an odd prime, $d=(p+1)/2$ and $G=\F_p^d$. For the test of whether the sum of $n$ whole group elements is zero, with worst-input success at least $2/3$, the exact widths are
\[
 \boxed{K_{\priv}=p(p-1),\qquad K_{\pub}=p\qquad\text{if }n-1\ge 40000p^3\log p.}
\]
\end{theorem}

For achievability, regard each vector as a polynomial of degree below $d$. Choose one of the $p-1$ nonzero evaluation points uniformly, count the evaluation of the sum, and accept with probability $2/3$ only when this evaluation is zero. A nonzero polynomial has at most $(p-1)/2$ roots. Thus the collision probability of this Reed--Solomon
evaluation test is at most $1/2$; compare~\cite[Section~3]{Stinson}. The private program stores both the point and the count; the shared program stores only the count.

\paragraph{Shared lower bound.}
Test on independent uniform inputs conditioned on each sum. At width below $p$ only the constant quotient is affordable, since every proper subgroup has index at least $p$. Equation~\eqref{eq:uniform} gives one constant channel within row TV
\[
 4(p-1)\sqrt{p\log(p-1)/(2(n-1))}<4/\sqrt{80000}<1/6.
\]
A constant channel cannot have success above $1/2$ on both labels. The conditional rows of a worst-input $2/3$ program would all meet that target, a contradiction. The test distribution is unchanged by seed-dependent permutations.

\paragraph{Private lower bound.}
Rather than approximate each posterior by an invariant law, we seek a nonzero sum at which a prescribed fraction of the acceptance probability at zero persists, up to a small error. Working with square roots of probabilities makes the error depend on the mass contributed by each cluster of states. We then choose hyperplane constraints to compensate for clusters that use fewer than $p$ centres.

\subsection{A cut and its state clusters}
Suppose a private program has width at most $k=p(p-1)-1$; pad with unused states. Retain the notation $U_i,S_i,V_i,R_g$ of Section~\ref{sec:uniform}. This time use the unnormalised Hellinger distance
\[
 \hd(v,w)=\|\sqrt v-\sqrt w\|_2,
 \qquad \hd(v,w)^2\le \KL(v\|w).
\]
The norm uses counting measure. The inequality is the Hellinger bound used in Lemma~\ref{lem:race}.

Apply the entropy identity of Section~\ref{sec:uniform} at a step $i\ge2$ with divergence at most $\log k/(n-1)$ in expectation. Let $C$ be the support of the exit posterior $V_i$, so $|C|\le k$. For each positive-mass entrance state $s$ put $\rho_s=\Pr(S_{i-1}=s)$ and $v_s=\Law(U_{i-1}\mid S_{i-1}=s)$. With $m=|G|$ we obtain
\begin{equation}\label{eq:entropycut}
 e(v)^2=\frac1m\sum_g\min_{c\in C}\hd(R_gv,c)^2,\qquad
 E:=\sum_s\rho_s e(v_s)^2\le\frac{\log k}{n-1}<\frac{1}{20000p^3}.
\end{equation}
Here $X_i$ is independent of the entrance state and $k<p^2$. The probabilities include the private randomness throughout.

\paragraph{Greedy selection.}
Assign each translate to a nearest centre with fixed tie breaking. Call it good if the distance is at most $\sqrt{3p}\,e(v)$. The good fraction is strictly greater than $1-1/(3p)\ge8/9$: each discarded squared distance strictly exceeds the threshold squared, and at zero error all shifts qualify.

Process the entrance states in order of nondecreasing error. Select a state if its good centres are disjoint from those of earlier selections. Otherwise attach it to one earlier selection sharing a good centre. The resulting clusters partition the entrance states. In a cluster with representative $z$ and $s_j$ used good centres of $z$, one has
\begin{equation}\label{eq:attach}
 \sum_j s_j\le k,\qquad e(z)\le e(v),\qquad
 \hd(v,R_a z)\le2\sqrt{3p}\,e(v)
\end{equation}
for each profile $v$ in that cluster and a suitable shift $a$. The last inequality follows by translating the two good shifts meeting at the same centre.

\subsection{Which shifts barely change a cluster?}
Fix a representative $z$. Its good shifts fall into $s_j$ cells according to their assigned centres. Choose a cell with probability proportional to its size and draw $g,g'$ independently and uniformly from that cell. Write $\xi=g-g'$, $f=\sqrt z$ and $\gamma$ for the good fraction. Then
\begin{equation}\label{eq:variance}
 \E\|R_\xi f-f\|_2^2=2\E\|R_gf-\E[R_gf\mid\mathrm{cell}]\|_2^2
 \le 2 e(z)^2/\gamma\le\tfrac94 e(z)^2.
\end{equation}
The equality is conditional variance. For the inequality compare with the square root of the assigned centre and omit the bad shifts from the sum defining $e(z)^2$.

\paragraph{Counting possible directions.}
Identify the characters of $G$ with linear forms via $u\mapsto\exp(2\pi\mathrm i u/p)$. Call a character rare if $\Pr(\chi(\xi)\ne1)<1/16$. Let $H_j$ be the common kernel of these characters. Rarity need not be closed under products; take a basis of their span from the rare characters themselves.

Given $r\in\{1,2,3\}$ independent rare characters, the two corresponding tuples of values at $g,g'$ agree with probability greater than $1-r/16$. Within each cell this probability is the sum of squared tuple frequencies, at most the largest frequency. Retaining one most frequent tuple per cell therefore retains more than $(8/9)(1-r/16)$ of \emph{all} shifts in aggregate. Each retained subset lies in one coset of index $p^r$. Consequently $s_j>(8/9)(1-r/16)p^r$. Three independent characters are impossible since $s_j\le k<p^2$. Thus
\begin{equation}\label{eq:cost}
 q_j=[G:H_j]\in\{1,p,p^2\},\qquad s_j>3q_j/4.
\end{equation}
For rank zero the second inequality uses $s_j\ge1$.

\paragraph{Motion on the kernel.}
For this calculation use the unitary Fourier transform $\widehat f(\chi)=m^{-1/2}\sum_x f(x)\overline{\chi(x)}$. For every nonrare character,
\[
 \E|1-\chi(\xi)|^2\ge\tfrac1{16}\,4\sin^2(\pi/p)\ge1/p^2,
\]
since $\sin(\pi/p)\ge2/p$. By Parseval in~\eqref{eq:variance}, $\sum_{\chi\ \mathrm{nonrare}}|\widehat f(\chi)|^2\le(9/4)p^2 e(z)^2$. For $x\in H_j$ all rare multipliers vanish in the translation difference, and the others have magnitude at most two. Thus $\hd(z,R_xz)\le3p e(z)$. For any attached $v$, apply~\eqref{eq:attach} at both ends, using commutativity. Since $4\sqrt{3p}\le4p$,
\begin{equation}\label{eq:kernel}
 \hd(v,R_xv)\le7p\,e(v)\qquad(x\in H_j).
\end{equation}

\subsection{Hyperplanes and acceptance probabilities}
When $q_j=p$, call the cluster a hyperplane cluster. Call it ordinary if $s_j\le9p/4$ and heavy otherwise. For every hyperplane put $b_j=(1-s_j/p)_+$. An ordinary cluster is deficient if $b_j>0$. We need two more precise motion estimates for the ordinary clusters.

\paragraph{Within an ordinary hyperplane.}
In the counting argument for one independent rare character, more than $3/4$ of all shifts are in the retained subsets in aggregate. One such subset $F$ consists of good shifts in a single cell and a single $H_j$-coset, and
\[
 |F|>3m/(4s_j)\ge |H_j|/3.
\]
Thus $F-F$ generates $H_j$: every proper subspace has size at most $|H_j|/p$, and $F$ would have to lie in one of its cosets. A shortest path using $F-F$ steps has length at most three. Indeed, translates of $F$ by its even vertices are disjoint, since an overlap gives a one-step shortcut. Three such translates cannot fit in one $H_j$-coset.

Every same-cell difference of good shifts moves $z$ by at most $2\sqrt{3p}\,e(z)$. Consequently every $x\in H_j$ moves an attached $v$ by at most $10\sqrt{3p}\,e(v)$, counting three steps and two attachments. Even if $x$ is the sum of a vector in $H_j$ and \emph{one more} same-cell difference, we have
\begin{equation}\label{eq:ordinary}
 \hd(v,R_xv)\le12\sqrt{3p}\,e(v)\le21\sqrt p\,e(v).
\end{equation}

\paragraph{All shifts in a deficient cluster.}
For a deficient cluster, $1/p\le b_j<1/4$ by~\eqref{eq:cost}. More than $1-b_j=s_j/p$ of the shifts are within $e(z)/\sqrt{b_j}$ of their nearest centres. These shifts are good, so they use at most $s_j$ centres. If each centre served only one $H_j$-coset, their fraction could not exceed $s_j/p$. Thus some same-cell difference $g_j\notin H_j$ costs at most $2e(z)/\sqrt{b_j}$. Any $x$ modulo $H_j$ is a multiple of $g_j$ with a centred coefficient of absolute value at most $(p-1)/2$. Use the representative bound $3p\,e(z)$ preceding~\eqref{eq:kernel} and add $4\sqrt{3p}\,e(v)$ for the two attachments. This gives
\begin{equation}\label{eq:deficient}
 \hd(v,R_xv)\le (7p+p/\sqrt{b_j})e(v)\le 5p\,e(v)/\sqrt{b_j}.
\end{equation}

\paragraph{From motion to acceptance.}
The unread suffix includes the chosen step and has uniform sum. Let $B_s(c)$ be the suffix acceptance probability from state $s$ given suffix sum $c$. Conditional on total $x$, the prefix state and prefix sum retain their joint law. Cluster $j$ contributes
\[
 A_j(x)=\sum_{s\in j}\rho_s\sum_y v_s(y+x) B_s(-y),\qquad
 A_j=A_j(0),\quad u_j^2=\sum_{s\in j}\rho_s e(v_s)^2,\quad u_j\ge0.
\]
If movement by $x$ costs at most $B e(v_s)$ throughout this cluster, the reverse triangle inequality applied to the vectors of square roots of the summands gives $|\sqrt{A_j(x)}-\sqrt{A_j}|\le B u_j$, since $0\le B_s\le1$ and movement by $-x$ costs the same. Thus $A_j(x)\ge A_j-2B\sqrt{A_j}\,u_j$.

\subsection{Choosing a nonzero sum}
Write $A=\sum_j A_j$, so $A\le1$ and $\sum_j u_j^2=E$. Put
\[
 \lambda=\frac{p+1}{2p}\le\frac23,\qquad m_0=d-1=\frac{p-1}{2}.
\]
We will find a single $x\ne0$ with
\begin{equation}\label{eq:target}
 \sum_j A_j(x)\ge\lambda A-42\sqrt{pE}-205p^2 E.
\end{equation}
To impose a hyperplane is to require $x\in H_j$. Any $m_0$ such constraints admit a common nonzero solution, counting repeated hyperplanes separately.

\paragraph{Clusters of codimension zero or two.}
On $H_j$, estimate~\eqref{eq:kernel} gives
\begin{equation}\label{eq:absorb}
 A_j(x)\ge A_j-14p\sqrt{A_j}u_j\ge\lambda A_j-147p^2u_j^2
\end{equation}
by completing the square and $1-\lambda\ge1/3$. Apply this everywhere to the codimension-zero clusters. If a codimension-two cluster occurs, it is unique by~\eqref{eq:cost}. The sum of all codimensions is then less than
\[
 2+\frac{k-3p^2/4}{3p/4}<d.
\]
Choose a nonzero point of the intersection and use~\eqref{eq:absorb} throughout. This implies~\eqref{eq:target}.

It remains to treat $r$ hyperplane clusters, with no codimension-two cluster. Let $h$ of them be heavy and $b=\sum_{j:\,q_j=p} b_j$. Only hyperplanes are counted in $r,h,b$. The state budget gives
\begin{equation}\label{eq:budget}
 r-b+\tfrac54 h\le\sum_{j:\,q_j=p}s_j/p\le k/p<p-1.
\end{equation}

\paragraph{The exceptional count $r=p-1$, $h=0$.}
At least one cluster $j$ is deficient. Among the other $p-2$ impose the $m_0$ heaviest by $A_i$ and choose a nonzero solution. The imposed clusters account for at least $m_0/(p-2)\ge\lambda$ of that other mass. If the solution is outside $H_j$, multiply it by a nonzero scalar so its image in $G/H_j$ equals that of $g_j$ from the deficient-cluster argument. This is possible in the one-dimensional quotient and preserves every imposed constraint.

Estimate~\eqref{eq:ordinary} now applies both to the imposed clusters and to $j$, using the extra same-cell difference only if needed. Together they account for at least a $\lambda$ fraction of all hyperplane mass at zero. Their total loss is at most
\[
 42\sqrt p\sum_j\sqrt{A_j}\,u_j\le42\sqrt{pE}
\]
by Cauchy--Schwarz. Other contributions are nonnegative. Combining with~\eqref{eq:absorb} for codimension zero proves~\eqref{eq:target} in this case.

\paragraph{All other hyperplane counts.}
For each hyperplane cluster define
\[
 c_j=\lambda\left(1-2b_j+\tfrac14\ind_{\{j\ \mathrm{heavy}\}}\right),\qquad
 f_j=3\lambda b_j.
\]
Then $c_j,f_j\ge0$ and $c_j+f_j\le5/6$. Also $\sum c_j\le m_0$. To see this it suffices to show $r-2b+h/4\le p-2$, since $\lambda(p-2)\le m_0$. For $h\ge1$ the left side is below $p-1-b-h$ by~\eqref{eq:budget}. For $h=0$, either $r\le p-2$ or $r\ge p$. In the latter case $b>r-p+1$, as needed.

Use lower bounds $L_j$ if imposed and $F_j$ valid everywhere, given by~\eqref{eq:kernel}--\eqref{eq:deficient}:
\[
 L_j=\begin{cases}
 A_j-42\sqrt{p A_j}\,u_j&\text{ordinary},\\
 A_j-14p\sqrt{A_j}\,u_j&\text{heavy},
 \end{cases}\qquad
 F_j=\begin{cases}
 (A_j-10p\sqrt{A_j/b_j}\,u_j)_+& b_j>0,\\
 0& b_j=0.
 \end{cases}
\]
Impose the hyperplanes corresponding to the $m_0$ largest positive differences $L_j-F_j$, or all positive differences if there are fewer. For a nonzero solution the sum of hyperplane contributions is at least
\[
 \sum_j(c_j L_j+(1-c_j)F_j)\ \ge\ \sum_j(c_j L_j+f_jF_j),
\]
where both sums run over hyperplane clusters. Indeed, the sum of the selected differences dominates every weighted sum of the differences with weights in $[0,1]$ totalling at most $m_0$. Adding $\sum_j F_j$ gives the first bound. The second uses $F_j\ge0$ and $c_j+f_j\le1$.

For a heavy cluster $c_j=5\lambda/4$. Completing the square gives $c_j L_j\ge\lambda A_j-205 p^2u_j^2$, since $\lambda(35/2)^2\le205$. For an ordinary cluster the lower bound is at least
\[
 \lambda A_j-42\sqrt{p A_j}\,u_j+
 \lambda\big(b_j A_j-30 p\sqrt{b_j A_j}\,u_j\big).
\]
The last term is at least $-225\lambda p^2u_j^2\ge-150p^2u_j^2$, also when $b_j=0$. Summing, using Cauchy--Schwarz on the linear losses and~\eqref{eq:absorb} on codimension zero, proves~\eqref{eq:target}.

\paragraph{Conclusion.}
Worst-input success at least $2/3$ implies $A\ge2/3$ and $\sum_j A_j(x)\le1/3$ at each nonzero sum. But by~\eqref{eq:entropycut},
\[
 42\sqrt{pE}+205p^2E<\frac{42/140+205/20000}{p}<\frac{1}{3p},
 \qquad \lambda A\ge\frac13+\frac{1}{3p}.
\]
This contradicts~\eqref{eq:target} and proves Theorem~\ref{thm:cubic}.

\section{Open questions and formal scope}\label{sec:formal}

Does the private error admit a bound $K^{O(1)}\exp(-\Omega(n/K^3))$
without a rank hypothesis? The shared lower example rules out a better
power of $K$ in the exponential for either model. It does not tell us
whether private coins require a larger power, or whether the polynomial
prefactor in Theorem~\ref{thm:private}(ii) can be removed. Even in the
zero-test example, the sufficient length in Theorem~\ref{thm:cubic}
need not be the least length at which the two exact widths are forced.
For two prescribed sums, is the private length of order
$T\log(1/\delta)$ uniformly for $3\le K<M$? The remaining case is
$K/M\to1$ with $\delta\to0$. At width two the obstruction in
Section~\ref{sec:strict} rules out such a bound.

\subsection*{Lean statements}
The supplement contains a Lean~4 development for the whole-letter model.
The initial state is fixed, the order may depend on the shared seed, and
the readout may be stochastic. The following entries distinguish results
about the channel from results about worst-case success on words.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declaration\\
\midrule
Exact implementation & \texttt{AbelianChannels.compile\_channel}\\
Entropy bound & \texttt{AbelianChannels.reader\_bound}\\
Eventual widths & \texttt{AbelianChannels.minimum\_budget}\\
Shared worst-case TV radius & \texttt{FrontChan.cubic}\\
Shared decomposition & \texttt{PositivePath.shared\_rows}\\
Cyclic obstruction & \texttt{FrontLower.cubic\_lower}\\
Free final read & \texttt{FreeRead.comparison}\\
Private bound at arbitrary rank & \texttt{PrivBlock.quintic}\\
Rank-restricted private bound & \texttt{PrivCubic.cubic}\\
Two sums, fixed success & \texttt{LengthReaders.fixed\_tradeoff}\\
Two sums, shared margin & \texttt{LengthReaders.variable\_tradeoff}\\
Two private states & \texttt{LengthReaders.private\_two}\\
At least three private states & \texttt{LengthReaders.private\_tradeoff}\\
One affordable quotient & \texttt{LengthTail.residual}\\
Collision game & \texttt{AbelianChannels.zero\_game}\\
Positive advantage & \texttt{Threshold.zero\_threshold}\\
Prescribed length & \texttt{Cubic.cubic\_separation}\\
\bottomrule
\end{tabular}
\end{center}

In Theorem~\ref{thm:shared}, \texttt{FrontChan.cubic} proves~\eqref{eq:sharederror}
and \texttt{PositivePath.shared\_rows} proves~\eqref{eq:positive}. For the lower bound the formal proof uses
a harmonic counter without the masking step of Section~\ref{sec:mask},
and returns the state. It proves the bound with constant 128 rather than
certifying the precise trigonometric estimate in the text.

Both parts of Theorem~\ref{thm:private} are verified for the conditional
rows of private programs. In part~(i), \texttt{PrivBlock.private\_rows}
also gives~\eqref{eq:private-error} with prefactor $K$ instead of $2K$.
The formal proofs minimise continuation costs over blocks rather than
constructing the ordinary paths by successive random mergers. They use
a finite coupling for Lemma~\ref{lem:race}. For part~(ii) the proof uses
$e(A)^2\prod_{p:\,r_p(A)\ge2}7$ in place of $w(A)$. This dominates the
sum of squared generator orders under the stated rank condition, and
the sum over subgroups is still bounded by an absolute constant times
the square of the ambient order. The earlier private estimate
\texttt{WidthRate.width\_rows} is included for comparison.
The private entrywise bounds in Appendix~\ref{sec:private-positive}
and the free-read comparison for the residual weight are written
arguments, not assertions of the formal TV bounds.

For Theorem~\ref{thm:length}, \texttt{LengthReaders.lengths\_eq}
identifies the sets of positive feasible lengths in the original reader
model and the two-sum development. All three parts, including the
integer maxima, are checked. For part~(i) the formal proof uses a cycle
potential instead of stopping the lifted walk. For part~(ii) it obtains
advantage $\exp(-128n/T)/4$ rather than the stronger constant in
Section~\ref{sec:mask}. The equality of the two shared optima by
symmetrisation is a separate written argument. The formal bounds in
Section~\ref{sec:single} include the single-quotient decomposition;
the general fixed-group harmonic lower bound is proved in the text.

For Theorem~\ref{thm:cubic} the formal proof uses a fixed minimum-error
shift in each cell in place of two random good shifts. This gives the
same length condition with a mean-square factor of $4$ in place of
$9/4$ and a quadratic coefficient of $300$ in place of $205$:
$42/140+300/20000<1/3$. The accompanying index records the remaining
zero-test formulas and their parameter ranges.

\appendix
\section{The private cubic rate under a rank bound}\label{sec:weighted}

We prove Theorem~\ref{thm:private}(ii) by finding a single cover for all
subgroups of order at most $K$ with sufficiently large scores. Two different
weights enter the proof. The first bounds the sum of squared orders in an
irredundant generating list. The second charges each occupied state the maximum
order of an individual subgroup labelling that state, not the order of
their joint span. This controls the number of extra
trajectories even when many subgroups require a cover.

\subsection{Two subgroup estimates}
Write $e(A)$ for the exponent of $A$ and $r_p(A)$ for the minimum number of
generators of its $p$-primary part $A_p$. Put
\[
 w(A)=e(A)^2\left(1+\sum_{p:\,r_p(A)\ge2}r_p(A)\right).
\]
For any irredundant generating list $F$ of $A$,
\begin{equation}\label{eq:gen-weight}
 \sum_{\chi\in F}\operatorname{ord}(\chi)^2\le w(A).
\end{equation}
Indeed, for each generator the others lie in a maximal subgroup of $A$, say
of index $p$. Assign this prime to the generator. In $A/pA$ its image lies
outside the span of all the others, so at most $r_p(A)$ generators are assigned
$p$. If $r_p(A)=1$, all the others lie in $pA$ and their orders divide
$e(A)/p$. Thus if $h>0$ generators are assigned primes of rank one, the primes
are distinct and each of these $h$ orders is at most $e(A)/2^{h-1}$. Their
squared orders sum to at most $e(A)^2$, as required.

\begin{lemma}\label{lem:subgroup-weights}
Suppose $B$ is a finite abelian group with $r_p(B)\le5$ except at one
possible prime where $r_p(B)\le6$. For an absolute $C_0\ge1$,
\[
 \sum_{A\in\mathcal A}\frac1{|A|}\le C_0|B|,
 \qquad \sum_{A\le B}w(A)\le C_0|B|^2,
\]
where $\mathcal A$ is any antichain of subgroups of $B$ under inclusion.
\end{lemma}

\begin{proof}
Consider a nontrivial component $B_p$ with cyclic factor orders $p^{a_i}$,
$a=a_1\ge a_2\ge\cdots>0$. Put $\lambda_j=\#\{i:a_i\ge j\}$ for $1\le j\le a$.
A subgroup of type $T$ has analogous heights $\mu_j\le\lambda_j$, by comparing
the dimensions of the subspaces killed by $p$ in $p^{j-1}T$ and $p^{j-1}B_p$.
Then $|T|=p^{\sum_j\mu_j}$ and $e(T)=p^{\#\{j:\mu_j>0\}}$. Counting embeddings
up to automorphisms bounds the number of subgroups of this type by
\begin{equation}\label{eq:type-hom}
 \frac{|\operatorname{Hom}(T,B_p)|}{|\operatorname{Aut}(T)|}
 \le 64p^{\sum_j\mu_j(\lambda_j-\mu_j)}.
\end{equation}
Indeed the homomorphism and endomorphism counts are $p^{\sum_j\mu_j\lambda_j}$
and $p^{\sum_j\mu_j^2}$, by taking minima of cyclic lengths. Modulo $p$, a
uniform endomorphism has block triangular matrix by cyclic length: maps to
strictly longer factors vanish there. The diagonal blocks are independent
uniform matrices. Exposing their columns requires at most six tests of
independence, each succeeding conditionally with probability at least $1/2$.
Invertibility modulo $p$ suffices since the cokernel then equals its own
$p$-multiple and hence vanishes.

For $|B_p|^{-2}\sum_{A_p\le B_p}e(A_p)^2$, the exponent of $p$ in the
bound for each type has column contributions
$\mu(\lambda-\mu)+2\ind_{\mu>0}-2\lambda$. These are at most $-1$ for
$2\le\lambda\le6$ and either $0$ or $-2$ for $\lambda=1$. If there are $d\ge1$
columns of height at least two, the nonincreasing $\mu_j$ on them admit at
most $(d+1)^6$ choices by counting each positive height. The rest are ones
followed by zeros. Since
$w(A)\le\prod_p e(A_p)^2\prod_{p:\,r_p(B)\ge2}(1+r_p(B))$, the normalised
factor for such a component is at most
\[
 448(d+1)^6p^{-d}(1-p^{-2})^{-1}\le C'/p
\]
for an absolute $C'$, since $(d+1)^6 2^{1-d}$ is bounded. For cyclic
components the factor is at most
$(1-p^{-2})^{-1}$ by direct summation. Subgroups factor over primes, and the
product is bounded since only finitely many primes have $C'/p>1$ and
$\prod_{j\ge2}(1-j^{-2})^{-1}=2$.

For the reciprocal sum divided by $|B_p|$, the column contribution is
$g(\lambda,\mu)=\mu(\lambda-\mu)-\mu-\lambda$. It is at most $-1$ for
$1\le\lambda\le5$. In these ranks even the sum over all subgroups has
normalised bound $64(a+1)^5p^{-a}\le C''/p$, again with bounded product.

At rank six let $\ell$ be the number of initial columns of height six, so
$\ell$ is the shortest ambient cyclic length. Here
$g(6,\mu)=-(\mu-2)(\mu-3)$. Fix the heights $\mu_j$ after $\ell$ and the
counts of $6,5,4,1,0$ among the first $\ell$ heights. The remaining positions
contain threes followed by twos. Thus only the third cyclic length can vary,
allowing length zero. If a later height is at least three, all initial heights
must be at least three and the type is fixed. Otherwise the third length is
at most $\ell$.

Realise the resulting types as nested groups inside the largest, by taking
successive multiples of the third cyclic factor by powers of $p$. A uniform
homomorphism of the largest group to $B_p$ restricts to a uniform homomorphism
on each smaller group. Indeed, the generator images are independent and a
cyclic generator of order $p^s$ maps uniformly into $B_p[p^s]$, the subgroup
killed by $p^s$. For $0\le s<\ell$, multiplication by $p$ maps $B_p[p^{s+1}]$
onto $B_p[p^s]$ since every ambient length is at least $\ell$.

Fix an antichain in $B_p$ with $N_T$ members of type $T$. The probability that
the restriction to $T$ is injective with image in the antichain is exactly
$N_T|\operatorname{Aut}(T)|/|\operatorname{Hom}(T,B_p)|$. These events are
disjoint along the chain, since two such images would be nested and of
different orders. Multiplying each probability by
$|\operatorname{Hom}(T,B_p)|/(|\operatorname{Aut}(T)|\,|T|\,|B_p|)$ and
using~\eqref{eq:type-hom} gives
\[
 \sum_{T\text{ in chain}}\frac{N_T}{|T|\,|B_p|}
 \le \max_{T\text{ in chain}}64p^{\sum_j g(\lambda_j,\mu_j)}.
\]
Each initial height other than two or three contributes at most $-2$.
Summing over the five fixed counts therefore costs at most
$(1-p^{-2})^{-5}$, and the later columns cost at most
$(a-\ell+1)^6p^{-(a-\ell)}$, uniformly bounded. Finally, fixing the actual
subgroups at all other primes leaves an antichain at this prime. Summing over
the fixed choices with the unrestricted bounds above proves the lemma.
\end{proof}

\subsection{A simultaneous cover}
Let $2\le K<m$. Assume that every $B\le\Gd$ of order at most $K$ satisfies
$r_p(B)\le5$ at all primes except possibly one fixed prime where we allow
$r_p(B)\le6$. Take $t=n-3$ middle letters with
$b=\lfloor t/K\rfloor\ge16K$. With $C_0$ from
Lemma~\ref{lem:subgroup-weights}, put
\[
 \eta=10^{-10},\qquad D_0=\exp\left(-\frac{\eta b}{2C_0K^2}\right),\qquad
 \Phi(A)=\exp\left(-\frac{\sum_e b_e(A)}{w(A)}\right).
\]
The sum runs over the whole middle path, including any incomplete final block.
In this appendix call $A\le\Gd$ with $|A|\le K$ cheap if
$\max_u\E_u \Phi(A)>D_0$, where the ordinary path starts in state $u$.

\begin{lemma}\label{lem:weighted-cover}
A single family of dual subgroups of total order at most $K$ covers all cheap
subgroups.
\end{lemma}

\begin{proof}
Otherwise take an inclusion-minimal collection $(A_i)_i$ of cheap subgroups
without such a cover. This is an antichain, since covering one member also
covers any member contained in it. By minimality, removing one member gives
a collection with a cover of total order at most $K$. Assign each remaining
member to a group containing it in that cover, and the removed member to
itself. Applying Lemma~\ref{lem:subgroup-weights} in
each group gives, for $d_i=|A_i|$,
\[
 \sum_i 1/d_i\le 2C_0K,\qquad \sum_i w(A_i)\le 2C_0K^2.
\]
For each label $i$, tilt an ordinary law $P_i$ from a maximising start by
$\Phi(A_i)$ to obtain $Q_i$. Write $D_i=\KL(Q_i\|P_i)$ and
$B_i=\E_{Q_i}\sum_e b_e(A_i)$. Then
\[
 D_i+B_i/w(A_i)=-\log\E_{P_i}\Phi(A_i)<\eta b/(2C_0K^2).
\]
Thus
\begin{equation}\label{eq:weighted-entropy}
 \sum_i D_i/d_i\le\eta b/K,\qquad \sum_i D_i\le\eta b,
 \qquad \sum_i B_i\le\eta b,
\end{equation}
using $d_i\le K$ for the middle inequality.

As in Lemma~\ref{lem:cover}, couple the tilted paths in blocks of $K$ steps.
Given the histories at entry to block $j$, run an ordinary reference trajectory
from each occupied state, keeping trajectories together once they meet. All
labels at the same initial state $u$ share its reference. For these labels let
$D_{j,u}$ be the sum of the divergences of their tilted block laws, each
conditioned on its own prefix, from the ordinary block law at $u$. In the
coupling of Lemma~\ref{lem:race} sample the tilted part conditionally on the
reference already drawn at $u$. This preserves the joint law of the
references and gives each label its prescribed tilted marginal. Let
$X_j$ count distinct tilted trajectories other than the reference, counted
separately at each initial state. Its conditional mean given the entry histories
is at most $\sum_u(9\sqrt{D_{j,u}}+128D_{j,u})$.

Give each occupied state weight $a_u=\max_{i\text{ at }u}d_i$. Let $V_j$ be
the sum of the weights at block entry and put
$x=b^{-1}\sum_j\E X_j$, $v=b^{-1}\sum_j\E V_j$. In each block
$\sum_u D_{j,u}/a_u$ is bounded by the sum of the individual divergences divided
by their respective $d_i$. After expectation and summation over blocks this
costs at most $\sum_i D_i/d_i$ by the chain rule, dropping the remainder.
Likewise the unweighted sum costs at most $\sum_i D_i$. Applying
Cauchy--Schwarz to $\sqrt{a_u}\sqrt{D_{j,u}/a_u}$ over states, histories and
blocks gives
\begin{equation}\label{eq:extra-weighted}
 x\le 9\sqrt{v\eta/K}+128\eta.
\end{equation}

\paragraph{Reducing the weight.}
In the first $\ell=\lfloor K/2\rfloor$ ordinary steps of each block recompute the
weights on the reference paths before every step. At each occupied row $u$
choose a label attaining $a_u$ using only ordinary history, and let $c_u$ be
its mean mismatch under the ordinary row. At each successor greedily pair
masses in distinct rows until at most one row has residual mass there. If
$W_u$ is the set of successors with residual mass in row $u$, the $W_u$ are
disjoint. By~\eqref{eq:guess}, the residual mass in row $u$ times $a_u$ is
at most $|W_u|+a_uc_u$. Thus with $V=\sum_u a_u$ the weighted paired mass
satisfies
\[
 \sum_{\mathrm{pairs}}z(a_u+a_{u'})\ge V-K-K\sum_u c_u,
\]
where each pair of mass $z$ in rows $u,u'$ is counted once.

To each pair assign a measurable subset of $[0,1]$ of
length $z/2$ disjoint from previous sets incident to either row. This is
possible since at each endpoint the previous sets have total length at most
$(1-z)/2$. Draw one uniform point and force all pairs selected by it to their
respective successors. For each unforced row use its law minus the forced
halves of all its paired masses, normalised. This preserves the marginals.
Each selected pair saves at least $\min(a_u,a_{u'})\ge(a_u+a_{u'})/(2K)$
in weight, additively even if several pairs meet, since the pairs are disjoint
and only a maximum survives. Taking expectations gives
\[
 \E[V_{\mathrm{next}}\mid\text{ordinary history}]
 \le (1-1/(4K))V+(1+\sum_u c_u)/4.
\]

Let $S$ at a step denote the sum over all labels of their ordinary row costs
at their \emph{tilted} positions. Pointwise after coupling,
$\sum_u c_u\le S+X_j$: representatives at different reference rows come from
different initial states, so each representative away from its tilted position
charges at most one unit to a distinct extra trajectory. Write $B_j^*,D_j^*$ for the expected
sums of tilted mismatches and conditional divergences in block $j$. The
row comparison~\eqref{eq:row-change} and the chain rule give
$\sum_{\mathrm{block}}\E S\le2(B_j^*+D_j^*)$.

Iterate the drift for $\ell$ steps, with $\rho=(1-1/(4K))^\ell\le e^{-1/12}$
since $\ell\ge K/3$. Later ordinary steps cannot increase the weight. At exit
the tilted weight is at most the final ordinary weight plus $KX_j$, as each
extra trajectory adds at most $K$. Consequently
\[
 \E V_{j+1}\le\rho\E V_j+\ell/4+(B_j^*+D_j^*)/2+(K+\ell/4)\E X_j,
\]
where $V_{b+1}$ denotes the last exit weight. Since $V_1\le K^2$, summing
and using~\eqref{eq:weighted-entropy} gives
\[
 (1-\rho)v\le K^2/b+K/8+\eta+(9K/8)x,\qquad v\le100K(1+x).
\]
Now~\eqref{eq:extra-weighted} implies $x\le90\sqrt{\eta(1+x)}+128\eta$,
so $x<0.002$ by $\sqrt{1+x}\le1+x$.

\paragraph{Reducing the number of states.}
In the remaining steps of a block, before any ordinary merger in that block,
use the single-pair coupling of Lemma~\ref{lem:cover} whenever the ordinary
cost sum of all labels at their reference positions is at most $1/(2K)$.
Indeed, by~\eqref{eq:guess} each row's joint subgroup then has order at most
$K$, but their orders sum to more than $K$ by infeasibility. Assigning each
successor to a largest entry therefore leaves some row with fewer successors
than its subgroup order, hence at least $1/(2K)$ mass outside its assignment.
The conditional merger probability given the ordinary history is thus at least
$1/(4K)$. Elsewhere any coalescing coupling suffices.

If $R_j$ is the probability of any ordinary merger in block $j$, the expected
number of eligible steps is at most $4KR_j$, by summing disjoint first-merger
probabilities. When there is no merger and $X_j=0$, both sets of positions
agree throughout. There are at least $K/2$ steps in the second part of the
block. Subtracting the expected number of steps with $S>1/(2K)$ gives
\[
 4KR_j\ge (K/2)(1-R_j-\E X_j)-4K(B_j^*+D_j^*).
\]
Here agreement was used only to count opportunities, not to condition the
merger probability. The tilted state count at exit is at most the entry count
minus the ordinary merger indicator plus $X_j$. Its total expected decrease
is therefore at least
\[
 \sum_j(R_j-\E X_j)\ge b(1-10x-16\eta)/9>b/10>K,
\]
contradicting the initial count.
\end{proof}

\subsection{Smoothing inside the cover}
\begin{proof}[Proof of Theorem~\ref{thm:private}(ii)]
Continue to assume $b\ge16K$. Fix a cover as in Lemma~\ref{lem:weighted-cover}
and let $U$ be its union, so $|U|\le K$. On each path through the first and
middle letters let $\nu$ be the conditional sum law. Within the subgroup $A$
chosen by Lemma~\ref{lem:smooth}, order the characters by decreasing
$|\widehat\nu(\chi)|$. Keep the span $C$ of the longest prefix with cheap
span; the empty prefix qualifies. If all characters are retained, put $z=0$.
Otherwise let $\chi$ be the next character, $z=|\widehat\nu(\chi)|$ and
$J=\spanof{C,\chi}$. Then $J$ is not cheap and $|J|\le K$.

For an irredundant list $F$ generating $J$, put
$h=\min_{\psi\in F}\prod_e|\widehat\mu_e(\psi)|$ over the middle edges.
By~\eqref{eq:disagreement}, $1-u^2\le-2\log u$ and~\eqref{eq:gen-weight},
\[
 \sum_e b_e(J)\le -\tfrac14 w(J)\log h,\qquad \Phi(J)\ge h^{1/4},
\]
with the usual convention at zero. Taking the list from the extended prefix
gives $h\ge z$, hence $z^2\le\Phi(J)$. If $\chi\notin U$, its cyclic subgroup
is itself not cheap. Applying the same bound to that singleton and writing
$f$ for the first edge gives
$z^2\le |\widehat\mu_f(\chi)|^2\Phi(\spanof{\chi})$.

Sum the latter bounds over all fixed $\chi\notin U$ of order at most $K$.
Conditionally on $f$, each score has mean at most $D_0$, so the total costs
at most $D_0\E R_f\le KD_0$ in expectation. For $\chi\in U$ there are at
most $C_0K^2$ possibilities for $C$ by Lemma~\ref{lem:subgroup-weights}
applied in the cover, since $w\ge1$. There are at most $K$ choices of $\chi$
for each. Summing scores over these fixed noncheap extensions of order at
most $K$, and including the previous contribution, gives
\[
 \E z^2\le (K+C_0K^3)D_0.
\]

After the penultimate edge $e$, smooth by $C^\perp$. The mean cost outside $A$ is
bounded by Lemma~\ref{lem:smooth} and contraction under convolution. Inside
$A$ the additional cost is at most $z\sqrt{R_e}/2$ by Parseval, since all
coefficients of $\nu$ on $A\setminus C$ have modulus at most $z$. The smoothed
law is invariant under the annihilator of a cover member containing $C$.
Grouping paths by these members and using the last uniform letter as in the
private construction gives a single $Q\in\mathcal P_K$ with
\[
 d(L,Q)\le 2\exp\left(-\frac{t}{128K^3}\right)
 +\frac12\sqrt{K(K+C_0K^3)}\exp\left(-\frac{\eta b}{4C_0K^2}\right),
\]
by Cauchy--Schwarz and $\E R_e\le K$. Here $b\ge n/(2K)$. For shorter lengths
$n<16K^2+3$ use the trivial error bound one and enlarge the absolute
prefactor. This proves the stated estimate.
\end{proof}

\subsection{Entrywise bounds for a private family}\label{sec:private-positive}
The argument of Section~\ref{sec:minorant} also yields private
decompositions $L=(1-\varepsilon)Q+\varepsilon R$ with $Q\in\mathcal P_K$ and a
channel $R$. With $b=\lfloor(n-3)_+/K\rfloor$ one may take
\[
 \varepsilon=\min\{1,4K^{3/2}\exp(-10^{-6}b/(4K^4))\}
\]
in general, and $\varepsilon=\min\{1,C'K^{5/2}\exp(-c'n/K^3)\}$ under the
rank hypothesis of Theorem~\ref{thm:private}(ii), for absolute positive
constants $C',c'$. The approximating readouts need not be the ones
used for the TV bounds.

To see this, follow either private proof up to the penultimate edge $e$.
Write $v$ for the preceding sum law and retain the notation $A,C,z$
from the corresponding proof. We can suppose $t=n-3\ge64K^3$, since
otherwise the general bound is one and $C'$ may be enlarged. In
particular $b\ge16K$. For the penultimate law $v*\mu_e$,
\[
 b_C(v*\mu_e)\le
 \sqrt{R_e}\left(\sum_{\chi\notin A}|\widehat v(\chi)|^2\right)^{1/2}
 + Kz .
\]
This follows by Cauchy--Schwarz outside $A$, and the threshold bound on
$A\setminus C$. By the squared estimate in the proof of Lemma~\ref{lem:smooth} and
$\E R_e\le K$, the first term has mean at most
$\sqrt{3K}\exp(-t/(128K^3))$. For the second use the bound on $\E z$
in Section~\ref{sec:private}, or $\E z\le\sqrt{(K+C_0K^3)D_0}$ above.
In general $\E z\le\sqrt K\exp(-10^{-6} b/(4K^4))$ and $t\ge Kb$,
so the sum of the two expectations is bounded by the first uncapped
expression. In the rank-restricted case, $b\ge n/(2K)$, $t\ge n/2$
and $D_0$ decays exponentially in $b/K^2$, giving the second bound.

Clip the penultimate law as in Section~\ref{sec:minorant}, now using
$C$. Each nonzero normalised law is still invariant under $C^\perp$.
Write $p_i$ for the ordinary path weights, $u_i$ for the end states,
$w_i$ for the clipped laws, $s_i$ for their masses and $s=\sum_i p_i s_i$.
When $\varepsilon<1$ we have $s\ge1-\varepsilon>0$. The joint law
\[
 J=\sum_{i:s_i>0}\frac{p_i s_i}{s}\,\delta_{u_i}\otimes\frac{w_i}{s_i}
\]
satisfies $sJ\le P$ entrywise for the original joint law $P$ of
penultimate state and sum. In the general case apply the affine
dimension argument to $J$. It is a convex combination of at most $K^2$ of
these arrays. Their original cheap witnesses therefore admit a common
cover. Under the rank hypothesis we already have a cover of the entire
pool. The last uniform letter gives a private mixture in either case,
and multiplying by the total retained mass recovers a subchannel of $L$.
This proves the asserted decomposition, with the case $\varepsilon=1$ trivial.

\begin{samepage}
\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.
\end{samepage}

\def\bibliofont{\normalfont\normalsize}

\end{document}